\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{24,55,94}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage{bookmark}
\hypersetup{
 pdftitle={Transcendence of Stirling-Ramanujan constants},
 pdfauthor={Antoine-Auguste Le Blanc},
 pdfsubject={Joint algebraic independence and the complete relation ideal},
 pdfkeywords={Stirling-Ramanujan constants; Stieltjes constants; algebraic independence}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem*{oddzetahyp}{Input (Z): numerical odd zeta independence}
\newtheorem*{generichyp}{Hypothesis (G): actual comparison genericity}
\newtheorem*{rankhyp}{Input $(L_0)$: logarithmic rank at integer arguments}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Cat}{\mathcal C}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Span}{Span}

\DeclareMathOperator{\Isom}{Isom}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\title{Transcendence of Stirling--Ramanujan constants\\[0.5em]
\large Joint algebraic independence and the complete relation ideal}
\author{Antoine-Auguste Le Blanc\thanks{%
\textbf{Author ID.} \texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}\\
\textbf{Email.} \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}}}
\date{January 1, 2027}

\begin{document}
\maketitle
\begin{abstract}
Using the odd-zeta independence, logarithmic rank and comparison
results of recent OpenAI preprints, we prove the Mu\~noz-P\'erez-Marco
conjecture on the transcendence of the Stirling--Ramanujan constants
$S_n$, $n\in\Z$. More generally, we establish the joint algebraic
independence over $\Qbar$ of $\pi$, all $S_n$ with $n\geq0$, all
Stieltjes constants, and all derivatives $\zeta^{(r)}(-n)$ with
$n\geq1$ and $r\geq2$. We determine the complete ideal of polynomial
relations among the integer-indexed Stirling--Ramanujan constants and
among the Laurent coefficients of the Riemann zeta function at integer
arguments. Exact transcendence-degree formulas are obtained for
arbitrary subfamilies and selections of derivatives. We prove that the
Glaisher--Kinkelin constant is transcendental. More generally, the
exponential of every nonzero element of the field generated by these
Laurent coefficients over $\Qbar$ is transcendental. The results extend to Stirling--Ramanujan
constants at positive rational arguments, with a complete classification
of their algebraic exponentials, and to rank formulas for generalized
Stieltjes constants. Independently of the cited preprints, we establish
dimension bounds for the spans of paired Stirling--Ramanujan constants
and odd zeta values, and determine all relations homogeneous for the
natural multigrading.
\end{abstract}

\section{Introduction}
\label{sec:introduction}

Stirling's formula and Euler--Maclaurin summation associate a constant
with each of the sums $\sum_{k=1}^{N}k^n\log k$, $n\geq0$.
With the normalization used by Mu\~noz and P\'erez-Marco
\cite{MP}, the Stirling--Ramanujan constant $S_n$ is defined by
\begin{equation}\label{eq:definitionS}
 \sum_{k=1}^{N}k^n\log k
   =A_n(N)\log N+C_n(N)+S_n+o(1),
 \qquad N\longrightarrow\infty,
\end{equation}
where $A_n\in\Q[N]$ and $C_n\in N\Q[N]$. Requiring $C_n$ to
have zero constant term fixes the normalization. The family includes
$S_0=\tfrac12\log(2\pi)$ and the logarithm $S_1$ of the
Glaisher--Kinkelin constant. It extends to negative indices by
\begin{equation}\label{eq:negativeS}
 S_{-1}=\gamma,\qquad S_{-k}=\zeta(k)\quad(k\geq2).
\end{equation}
Mu\~noz and P\'erez-Marco give integral representations for these
constants as exponential periods over $\Q(t,e^{-t})$ and conjecture
that every $S_n$, $n\in\Z$, is transcendental
\cite[Conjecture 1]{MP}. They also ask about algebraic independence
for the subfamily indexed by $n\geq-1$, using an equivalent rational
affine normalization by Upsilon constants.

The connection with the Riemann zeta function is the classical identity
\begin{equation}\label{eq:normalizationintro}
 S_n=-\zeta'(-n)-H_n\zeta(-n),\qquad
 H_n=\sum_{k=1}^{n}\frac1k,\qquad H_0=0.
\end{equation}
It is recorded by Adamchik \cite[Proposition 4]{Adamchik98}, with
$S_n=\log A_n$, and agrees with \cite[Corollary 1.5]{HP}.
This identity places the arithmetic of the Stirling--Ramanujan
constants alongside that of zeta derivatives and Laurent coefficients.
We use the Stieltjes convention
\begin{equation}\label{eq:stieltjes}
 \zeta(1+z)=\frac1z+
       \sum_{j=0}^{\infty}\frac{(-1)^j\gamma_j}{j!}z^j,
 \qquad \gamma_0=\gamma.
\end{equation}
Thus $S_{-1}$ and $\gamma_0$ denote the same number.

Classical arithmetic results for the negative-index family include
Ap\'ery's irrationality of $\zeta(3)$ \cite{Apery79}, the
Ball--Rivoal theorem that infinitely many odd zeta values are irrational
\cite{BallRivoal01}, and Zudilin's theorem that at least one of
$\zeta(5),\zeta(7),\zeta(9),\zeta(11)$ is irrational
\cite{Zudilin01}. The arithmetic questions concerning Euler's
constant are surveyed in \cite{Lagarias13}. For the broader
period-theoretic setting, Brown's work distinguishes algebraic
independence of motivic odd zeta elements from the corresponding
numerical assertion \cite[Section 3.2]{Brown12},
\cite[Section 3.2]{Brown14}. The numerical and comparison results
used in the present paper are specified in Section~\ref{sec:inputs}.

We study Stirling--Ramanujan constants, Stieltjes constants and
higher zeta derivatives together. The main result is the following
joint independence theorem. As usual, independence of an infinite
family means independence of every finite subfamily.

\begin{theorem}[Joint independence]\label{thm:main}
The family
\begin{equation}\label{eq:mainfamily}
 \{\pi\}\ \cup\ \{S_n:n\geq0\}\ \cup\ \{\gamma_j:j\geq0\}
 \ \cup\
 \{\zeta^{(r)}(-n):n\geq1,\ r\geq2\}
\end{equation}
is algebraically independent over $\Qbar$.
Equivalently, the family
\begin{equation}\label{eq:derivativefamily}
 \{\pi,\log(2\pi)\}\ \cup\ \{\gamma_j:j\geq0\}
 \ \cup\
 \{\zeta^{(r)}(-n):n\geq1,\ r\geq1\}
\end{equation}
is algebraically independent over $\Qbar$.
\end{theorem}

The equivalence follows from \eqref{eq:normalizationintro}, since
$\zeta(-n)$ is rational for $n\geq0$ and
$S_0=\tfrac12\log(2\pi)$. In particular, the theorem gives an
exact transcendence degree for every finite block of the two
families of constants.

\begin{corollary}\label{cor:core}
For every $K,N\geq0$,
\begin{equation}\label{eq:finitecore}
 \trdeg_{\Qbar}\Qbar
   (\pi,S_0,\ldots,S_K,\gamma_0,\ldots,\gamma_N)=K+N+3.
\end{equation}
In particular, $\pi,S_{-1},S_0,S_1,\ldots$ are algebraically
independent.
\end{corollary}

The full integer-indexed family necessarily has algebraic relations.
Euler's formula, for example, gives $S_{-4}=\tfrac25 S_{-2}^2$,
while the functional equation pairs positive even and negative
odd indices:
\[
 S_{-2m-1}=\frac{(-1)^{m+1}2(2\pi)^{2m}}{(2m)!}\,S_{2m}.
\]
We determine the complete ideal of relations in
Theorem~\ref{thm:ideal}. It is generated by these functional-equation
identities and Euler's even-zeta identities. This description also
determines the field generated by any subfamily, the algebraic
degrees of omitted constants, and the relations among simultaneous
linear combinations. It implies the Mu\~noz-P\'erez-Marco conjecture
for every integer index.

The method begins by removing the leading monomial from each zeta
germ and taking its formal logarithm. Reflection then gives linear
relations between the normalized coefficients at $k$ and $1-k$.
The only shared coordinate outside the coefficient field is
$\gamma_0+\log(2\pi)$, which occurs in degree one. Triangular
changes of variables return to the ordinary Taylor and Laurent
coefficients. Keeping track of this process also gives exact ranks
for selections of derivative orders with gaps, rather than only
for complete initial segments.

Two further directions concern exponentiation and rational arguments.
Logarithms of algebraic numbers are treated using Kummer pairs;
Dirichlet characters describe the reflection relations for rational
Hurwitz-zeta arguments. These give the following consequences.

\begin{theorem}[Exponentials and rational shifts]\label{thm:headline}
For every finitely supported family of algebraic numbers $a_n$,
$n\in\Z$, not all zero, the number
\[
  \exp\left(\sum_{n\in\Z}a_nS_n\right)
\]
is transcendental. In particular the $e^{S_n}$ are multiplicatively
independent modulo $\Qbar^\times$.

For $n\geq0$ and positive rational $x$, the shifted constant
$S_n(x)=-\zeta'(-n,x)-H_n\zeta(-n,x)$ is transcendental.
Its exponential is transcendental except when $n=0$ and
$x\in\{1/2,3/2,5/2,\ldots\}$, in which case it is algebraic.
\end{theorem}

The first assertion includes the Glaisher--Kinkelin constant
$e^{S_1}$. The rational-argument results extend to exact rank
formulas for shifted Stirling--Ramanujan constants and Stieltjes
constants of a fixed denominator.

There are also consequences that use only classical results.
Theorem~\ref{thm:bounds} bounds the dimensions over $\Qbar$ of
the spans of paired constants $S_{2m}$ and $S_{-2m-1}$, including
their intersection. Proposition~\ref{prop:homogeneous} determines
all relations homogeneous for the natural multigrading and gives
exact dimensions for fixed-multidegree products. Their proofs use
the displayed pairing, nonvanishing and the transcendence of $\pi$.

Section~\ref{sec:inputs} records the numerical inputs and their
comparison-theoretic alternative. Sections~\ref{sec:classical}--\ref{sec:periods}
treat the normalization and leading coefficients, and
Section~\ref{sec:jets} proves the joint independence theorem.
Section~\ref{sec:relations} classifies integer-indexed relations and
contains the classical dimension results. Sections~\ref{sec:sparse},
\ref{sec:exponentials} and~\ref{sec:rational} treat sparse derivatives,
exponentials and rational arguments, respectively. The final section
returns to the Upsilon normalization and the original conjecture.

\section{The two direct inputs and the comparison alternative}
\label{sec:inputs}

\subsection{The coefficient field and the numerical odd zeta input}

We use the explicitly defined coefficient field
\begin{equation}\label{eq:Mzero}
 M_0=\Qbar\bigl(\pi,\zeta(3),\zeta(5),\ldots\bigr).
\end{equation}
Euler's formula gives
\begin{equation}\label{eq:Minclusions}
 \Qbar\subset M_0,\qquad \pi\in M_0,\qquad
 \zeta(k)\in M_0\quad(k\geq2).
\end{equation}
This definition does not depend on a comparison category. The logarithmic
rank theorem in \cite{XXIX} is stated over a larger period field;
Proposition~\ref{prop:rank-descent} below gives the descent to $M_0$.
All field operations include inverses of nonzero elements.

\begin{oddzetahyp}
The numbers $\pi,\zeta(3),\zeta(5),\ldots$ are algebraically independent
over $\Qbar$. Equivalently, for every finite list of distinct odd integers
$d_1,\ldots,d_q\geq3$,
\begin{equation}\label{eq:Zinput}
 \trdeg_{\Qbar}\Qbar(\pi,\zeta(d_1),\ldots,\zeta(d_q))=q+1.
\end{equation}
\end{oddzetahyp}

This is exactly the numerical assertion of \cite[Theorem 1.1]{OZ}.
It is recalled with attribution in Theorem~\ref{thm:oddindependence}.
No assertion of comparison genericity is needed in the direct argument
once (Z) and $(L_0)$ are available. Section~\ref{sec:periods} also gives the
full alternative implication $(G)\Longrightarrow(Z)$.

\subsection{Normalized logarithmic coefficients}

For every integer $k$, write the nonzero meromorphic germ at $z=0$ as
\[
 \zeta(k+z)=a_k z^{\nu_k}(1+O(z)),\qquad a_k\ne0,
\]
and define
\begin{equation}\label{eq:Jdefinition}
 J_{k,d}=[z^d]\log\left(\frac{\zeta(k+z)}{a_kz^{\nu_k}}\right),
 \qquad d\geq1.
\end{equation}
The logarithm is the formal logarithm of a series with constant term
one; there is no branch choice. At $k=1$ the leading monomial is
$z^{-1}$, and at a negative even integer it is $\zeta'(k)z$.

Let $V=\bigoplus_{k\in\Z}\Qbar e_k$. The functional equation acts on
the integer Tate labels by
\begin{equation}\label{eq:reflection}
 k\longmapsto1-k.
\end{equation}
There are no fixed integer labels. The orbits are
$\{0,1\},\{-1,2\},\{-2,3\},\ldots$.

\begin{rankhyp}
For any finite subsets $I_d\subset\Z$, with $I_d$ empty except for
finitely many $d\geq1$, the field $M_0$ above satisfies
\begin{equation}\label{eq:rankhyp}
 \begin{split}
 &\trdeg_{M_0} M_0(J_{k,d}:d\geq1,\ k\in I_d)\\
 &\hspace{1em}=
 \sum_{d\geq1}\dim_{\Qbar}\Span
 \bigl\{(e_k+(-1)^d e_{1-k},\delta_{d,1}):k\in I_d\bigr\},
 \end{split}
\end{equation}
where the vectors on the right belong to $V\oplus\Qbar$.
\end{rankhyp}

The source of this input is the unit-row specialization of
\cite[Theorem 131.1]{XXIX}. There $T=\mathbf1(1)$,
$L(T^k,s)=\zeta(s+k)$, and $(T^k)'=T^{1-k}$; the trace of each Tate
label is one. Thus the reflection and the extra degree-one coordinate
are precisely those of \eqref{eq:rankhyp}. The following classical
calculation proves that the upper bound already holds over $M_0$ and
justifies descent from the coefficient field of the source theorem.

\subsection{Reflection and descent to the coefficient field}
\label{subsec:rank-descent}

Put $L=\log(2\pi)$ and
$H_n^{(d)}=\sum_{j=1}^n j^{-d}$, with $H_0^{(d)}=0$.
The following identities use only the classical functional equation.

\begin{lemma}[Normalized functional-equation relations]
\label{lem:normalized-functional-equation}
For $n\geq0$ and $d\geq1$ one has
\begin{equation}\label{eq:normalized-FE}
 J_{-n,d}-(-1)^dJ_{n+1,d}
 =\begin{cases}
    L+\gamma_0-H_n,&d=1,\\[2pt]
    b_{n,d},&d\geq2,
   \end{cases}
\end{equation}
where
\begin{equation}\label{eq:normalized-FE-offsets}
 b_{n,d}=\frac{\eta_{n,d}\zeta(d)-H_n^{(d)}}{d}\in M_0,
 \qquad
 \eta_{n,d}=
 \begin{cases}
  1,&d\geq3\text{ odd},\\
  (-1)^n(1-2^{1-d}),&d\geq2\text{ even}.
 \end{cases}
\end{equation}
The identities include $n=0$, where the reflected zeta germ has a
pole, and positive even $n$, where the zeta germ has a trivial zero.
\end{lemma}

\begin{proof}
Put
\[
 U_k(z)=\frac{\zeta(k+z)}{a_kz^{\nu_k}}\in1+z\C[[z]],
 \qquad
 \chi(s)=2^s\pi^{s-1}\sin(\pi s/2)\Gamma(1-s).
\]
Here $\nu_1=-1$, $a_1=1$; at a negative even integer $k$,
$\nu_k=1$ and $a_k=\zeta'(k)$; at the remaining integers,
$\nu_k=0$ and $a_k=\zeta(k)\ne0$.
For $n\geq0$, write
\[
 \chi(-n+z)=\beta_n z^{\mu_n}\Phi_n(z),
 \qquad \Phi_n(z)\in1+z\C[[z]],
\]
where $\mu_n=1$ for even $n$ and $\mu_n=0$ for odd $n$.
The functional equation gives
\[
 \nu_{-n}=\mu_n+\nu_{n+1},\qquad
 a_{-n}=\beta_n a_{n+1}(-1)^{\nu_{n+1}},\qquad
 U_{-n}(z)=\Phi_n(z)U_{n+1}(-z).
\]
In particular, at $n=0$ one has $\beta_0=1/2$ and
$\nu_1=-1$, so the leading coefficient is
$a_0=(1/2)(-1)=-1/2$. This accounts explicitly for the zero of
$\chi(z)$ cancelling the pole of $\zeta(1-z)$.
At $n=2m\geq2$ the leading coefficient is
\[
 a_{-2m}=\frac{(-1)^m(2m)!}{2(2\pi)^{2m}}\zeta(2m+1),
\]
so precisely the first derivative is removed at a trivial zero.

After removal of these leading monomials, the remaining gamma and
sine factors give the identity
\begin{equation}\label{eq:normalized-chi}
 \Phi_n(z)=e^{Lz}\frac{\Gamma(n+1-z)}{n!}
 \begin{cases}
  \dfrac{\sin(\pi z/2)}{\pi z/2},&n\text{ even},\\[6pt]
  \cos(\pi z/2),&n\text{ odd}.
 \end{cases}
\end{equation}
Every factor on the right has constant term one. The classical
products for gamma and sine yield, as formal power series,
\begin{align*}
 \log\frac{\Gamma(n+1-z)}{n!}
  &=(\gamma_0-H_n)z
     +\sum_{d\geq2}\frac{\zeta(d)-H_n^{(d)}}{d}z^d,\\
 \log\frac{\sin(\pi z/2)}{\pi z/2}
  &=-\sum_{r\geq1}\frac{2^{1-2r}\zeta(2r)}{2r}z^{2r},\\
 \log\cos(\pi z/2)
  &=-\sum_{r\geq1}
       \frac{(2-2^{1-2r})\zeta(2r)}{2r}z^{2r}.
\end{align*}
For example, the first identity follows from
$\Gamma(n+1-z)/n!=\Gamma(1-z)\prod_{j=1}^n(1-z/j)$
and the product expansion
$\log\Gamma(1-z)=\gamma_0z+\sum_{d\geq2}\zeta(d)z^d/d$.
The cosine identity follows by subtracting the displayed sine identity
at $z$ from the same identity at $2z$.
Taking formal logarithms of
$U_{-n}(z)=\Phi_n(z)U_{n+1}(-z)$ and comparing coefficients now proves
\eqref{eq:normalized-FE}--\eqref{eq:normalized-FE-offsets}.
\end{proof}

\begin{proposition}[Descent of the logarithmic rank]
\label{prop:rank-descent}
The unit-row specialization of the rank theorem
\cite[Theorem 131.1]{XXIX} implies $(L_0)$ over the field
$M_0$ in \eqref{eq:Mzero}.
\end{proposition}

\begin{proof}
For a finite collection of sets $I_d$, denote the right side of
\eqref{eq:rankhyp} by $r(I)$. We first prove the classical upper bound
\begin{equation}\label{eq:classical-rank-upper}
 \trdeg_{M_0}M_0(J_{k,d}:d\geq1,\ k\in I_d)\leq r(I).
\end{equation}
In each degree, every $\Qbar$-linear relation among the row vectors
in \eqref{eq:rankhyp} gives an $M_0$-valued linear combination of
the corresponding logarithmic coefficients. For $d\geq2$, this
follows orbit by orbit from \eqref{eq:normalized-FE}.
For $d=1$, a row relation has equal coefficients $a_n$ on the two
labels of each orbit $\{-n,n+1\}$, and its last coordinate gives
$2\sum_n a_n=0$. Consequently,
\[
 \sum_n a_n(J_{-n,1}+J_{n+1,1})
 =\sum_n a_n(L+\gamma_0-H_n)
 =-\sum_n a_nH_n\in\Qbar.
\]
Missing labels have coefficient zero. A basis of each row span thus
expresses all selected coefficients in that degree as affine
combinations over $M_0$ of at most the corresponding rank many
selected coefficients. Summing over the finitely many degrees proves
\eqref{eq:classical-rank-upper}.

Let $\mathcal P$ be the field defined in Section 131 of \cite{XXIX},
generated over $\Qbar$ by entries of the actual Betti--de Rham
comparison matrices on its arithmetic category. The Tate comparison
gives $2\pi i\in\mathcal P$, and the zeta period matrices give
$\zeta(k)\in\mathcal P$ for every $k\geq2$, as recorded in
\cite[Lemma 131.3]{XXIX}. Thus $M_0\subset\mathcal P$.
The source rank theorem, specialized to the integer Tate labels,
gives
\[
 r(I)=\trdeg_{\mathcal P}\mathcal P(J_{k,d}:d\geq1,\ k\in I_d)
 \leq\trdeg_{M_0}M_0(J_{k,d}:d\geq1,\ k\in I_d).
\]
Indeed, a subfamily independent over $\mathcal P$ remains independent
over its subfield $M_0$. Combining this lower bound with
\eqref{eq:classical-rank-upper} gives \eqref{eq:rankhyp}.
Neither (Z) nor the alternative comparison hypothesis (G) is needed
for this descent from the numerical rank theorem.
\end{proof}

\subsection{Actual comparison genericity as an alternative input}

We describe the restriction of the comparison framework needed
for the alternative argument in Section~\ref{sec:periods}.
Section~\ref{sec:exponentials} will also use Kummer pairs.

Let $\Cat$ be a neutral Tannakian category over $\Q$, equipped with
Betti and de Rham fibre functors $B$ and $D$ and an actual complex
comparison isomorphism
\[
 P:B\otimes_{\Q}\C\longrightarrow D\otimes_{\Q}\C.
\]
The data needed below consist of Tate objects, an exact tensor mixed
Hodge realization compatible with $B$ and $P$, and the geometric odd
zeta objects constructed by Dupont
\cite{Dupont}. In particular, the category is to contain their extension
diagrams and subquotients with the given comparisons and filtrations.

For a full Tannakian subcategory $\mathcal D\subset\Cat$ generated
by finitely many objects and closed under subquotients, write
\[
 Z_{\mathcal D}
   =\Isom^{\otimes}_{\Qbar}(B_{\Qbar}|_{\mathcal D},
                           D_{\Qbar}|_{\mathcal D}).
\]
Let $Z_{\mathcal D,*}$ denote the geometric component containing the
actual comparison. Genericity of that point means injectivity of
evaluation
\begin{equation}\label{eq:genericity}
 \mathcal O(Z_{\mathcal D,*})\longrightarrow\C,
 \qquad f\longmapsto f(P).
\end{equation}

\begin{generichyp}
Such a category and realization data exist, retain the actual
comparisons of the geometric odd zeta objects and the Tate objects,
and preserve their rational mixed Hodge structures. The comparison
point is generic in the sense of \eqref{eq:genericity} on every full
Tannakian subcategory generated by finitely many of these objects.
\end{generichyp}

Only this restriction of complex comparison genericity enters the
alternative proof. The actual period matrices on the Tate and odd zeta
objects are essential: genericity of an unrelated formal comparison point
would not identify the numerical constants in (Z).

\subsection{Source statements and the two routes}

There are two routes to Theorem~\ref{thm:main} and its consequences
for the additive integer-indexed family.
\begin{enumerate}
\item \emph{Direct numerical route.} The numerical assertion
\cite[Theorem 1.1]{OZ} supplies (Z).
Theorem 131.1 of \cite{XXIX}, its period-field inclusion, and
Proposition~\ref{prop:rank-descent} supply $(L_0)$ over $M_0$.
The argument then uses the classical functional equation, the explicit
rank calculation, triangular changes of coordinates, and polynomial
elimination.
\item \emph{Comparison route.} The structural realization of
\cite[Theorem 9.2]{XXIX}, comparison retention of
\cite[Proposition 37.2]{XXIX}, and complex genericity of
\cite[Proposition 50.3]{XXIX} supply (G).
Section~\ref{sec:periods} gives (Z) from (G); combining it with $(L_0)$
yields the same conclusions.
\end{enumerate}
The direct route uses the numerical source theorems and the inclusion
$M_0\subset\mathcal P$ established in Proposition~\ref{prop:rank-descent}.
The comparison route additionally invokes Proposition 50.3 of Paper XXIX
to obtain (Z) from (G). This distinction concerns which source statements
are invoked here, and makes no assertion about independence among their
foundational proofs.

The roles of the two direct inputs are separate. Input (Z) controls
leading period coefficients, including the first derivatives at trivial
zeros. Input $(L_0)$ controls the positive coefficients after the leading
monomial has been removed. This distinction explains the parity split
in the proof and ensures that the even-index constants are included.

\paragraph{Scope of the additional inputs.}
For Proposition~\ref{prop:periodfield} and the assertions over
$\mathcal P$ we retain the full coefficient field of the rank theorem.
Section~\ref{sec:exponentials} uses the complex comparison theorem
on induced Kummer pairs to treat logarithms of algebraic numbers.
Section~\ref{sec:rational} uses the character rows of the rank theorem
and its reflection formula in addition to the Tate rows. The rational
Stieltjes ranks over $\mathcal K$ also use the Kummer conclusion of
Theorem~\ref{thm:kummer}; the ranks over $\mathcal P$ use the character
form of the source rank theorem.
The numerical and comparison statements are invoked as results of
the cited preprints. Theorem~\ref{thm:bounds} and
Proposition~\ref{prop:homogeneous} use neither preprint.

\section{Classical normalization and the parity split}
\label{sec:classical}

We use Bernoulli numbers with
\[
 \frac{t}{e^t-1}=\sum_{j=0}^{\infty} B_j\frac{t^j}{j!},
 \qquad B_1=-\frac12.
\]

\begin{proposition}[Normalization]\label{prop:normalization}
For $n\geq0$, the constant defined by \eqref{eq:definitionS} is
\begin{equation}\label{eq:normalization}
 S_n=-\zeta'(-n)-H_n\zeta(-n).
\end{equation}
In particular,
\[
 S_0=\frac12\log(2\pi),\qquad
 S_1=\frac1{12}-\zeta'(-1).
\]
\end{proposition}

\begin{proof}
Euler--Maclaurin summation, uniformly for $s$ near $-n$, gives
\begin{equation}\label{eq:EM}
 \sum_{k=1}^{N} k^{-s}
 =\zeta(s)+\frac{N^{1-s}}{1-s}+\frac12N^{-s}
 -\sum_{r=1}^{L}\frac{B_{2r}}{(2r)!}
          (s)_{2r-1}N^{1-s-2r}+R_L(s,N),
\end{equation}
where $(s)_j=s(s+1)\cdots(s+j-1)$. Choose an integer
$L>(n+1)/2$ and a neighbourhood of $-n$ on which
$\Re s>1-2L$.
The integral remainder and its $s$-derivative then tend to zero
uniformly on a smaller neighbourhood. Apply $-\partial_s$ and set
$s=-n$. The zeta term contributes $-\zeta'(-n)$ to the constant term.
The differentiated Bernoulli terms with $2r>n+1$ are
$O(N^{n+1-2r}\log N)=o(1)$; the chosen truncation includes every
term that can contribute to the constant term.

The terms $N^{1-s}/(1-s)$ and $\tfrac12N^{-s}$ contribute no
nonlogarithmic constant for $n\geq0$. A Bernoulli term can contribute
one only if $n+1-2r=0$, so $n$ must be odd. In that case
\[
 \left.\frac{d}{ds}(s)_n\right|_{s=-n}
 =(-1)^n n!\sum_{j=0}^{n-1}\frac1{-n+j}
 =(-1)^{n+1}n!H_n=n!H_n,
\]
where the last equality uses that $n$ is odd.
Its contribution is therefore
$B_{n+1}H_n/(n+1)=-H_n\zeta(-n)$. For positive even $n$,
$\zeta(-n)=0$ and there is no such term. For $n=0$, $H_0=0$.
This proves \eqref{eq:normalization} in all cases. Finally,
$\zeta'(0)=-\tfrac12\log(2\pi)$ and $\zeta(-1)=-1/12$ give
the two displayed examples.
\end{proof}

\begin{proposition}[Parity identities]\label{prop:parity}
For $m\geq1$,
\begin{equation}\label{eq:evenderivative}
 \zeta'(-2m)
 =(-1)^m\frac{(2m)!}{2(2\pi)^{2m}}\zeta(2m+1),
\end{equation}
and hence
\begin{equation}\label{eq:Seven}
 S_{2m}
 =(-1)^{m+1}\frac{(2m)!}{2(2\pi)^{2m}}\zeta(2m+1).
\end{equation}
For every odd $n\geq1$,
\begin{equation}\label{eq:Sodd}
 S_n=\zeta(-n)
       \left(\frac{\zeta'(n+1)}{\zeta(n+1)}
                    -\gamma-\log(2\pi)\right).
\end{equation}
\end{proposition}

\begin{proof}
Use the functional equation
\begin{equation}\label{eq:functionalequation}
 \zeta(s)=2^s\pi^{s-1}\sin(\pi s/2)\Gamma(1-s)\zeta(1-s).
\end{equation}
At $s=-2m$, the sine factor has a simple zero and derivative
$\tfrac\pi2(-1)^m$. The other factors are nonzero. Evaluation gives
\eqref{eq:evenderivative}; \eqref{eq:Seven} follows from
\eqref{eq:normalization}. At $s=-n$ with $n$ odd, logarithmic
differentiation gives
\[
 \frac{\zeta'(-n)}{\zeta(-n)}
  =\log(2\pi)+\gamma-H_n
                     -\frac{\zeta'(n+1)}{\zeta(n+1)},
\]
because the cotangent term vanishes and
$\Gamma'(n+1)/\Gamma(n+1)=H_n-\gamma$. Substitute in
\eqref{eq:normalization}.
\end{proof}

For illustration,
\[
 S_2=\frac{\zeta(3)}{4\pi^2},\qquad
 S_4=-\frac{3\zeta(5)}{4\pi^4},\qquad
 S_6=\frac{45\zeta(7)}{8\pi^6}.
\]
These constants belong to $M_0$. Consequently, independence
\emph{over $M_0$} of normalized logarithmic coefficients does not decide
their arithmetic nature. The next section supplies the required
absolute independence inside $M_0$.

\section{The leading coefficients at trivial zeros}
\label{sec:periods}

This section records the leading-coefficient input with its attribution
and gives its complete alternative derivation from comparison genericity.
For the leading-coefficient step of the direct proof of
Theorem~\ref{thm:main}, only (Z), the classical functional
equation, and the inclusions \eqref{eq:Minclusions} are needed. The
geometric argument below provides the alternative $(G)\Longrightarrow(Z)$
and explains why each distinct odd weight contributes one additional
period coordinate.

\subsection{The comparison group of finite odd zeta extensions}

Set $\tau=2\pi i$. Dupont's geometric odd zeta objects have a split
Tate quotient and a period matrix with first row
$1,\zeta(3),\zeta(5),\ldots$ and diagonal entries
$1,\tau^3,\tau^5,\ldots$
\cite[Definition 4.10 and Proposition 4.11, equation (36)]{Dupont}.
Pulling back along a Tate summand of that quotient gives, for every
odd $d\geq3$, an extension
\begin{equation}\label{eq:extension}
 0\longrightarrow\Q(0)\longrightarrow E_d
       \longrightarrow\Q(-d)\longrightarrow0
\end{equation}
with period matrix
\begin{equation}\label{eq:zetamatrix}
 \begin{pmatrix}1&\zeta(d)\\0&\tau^d\end{pmatrix}.
\end{equation}
These rank-two objects are obtained as subobjects of the geometric
multi-extension; a separate rank-two geometric pair is not needed.
Changing the direction of comparison inverts the matrices and leaves
the generated field unchanged.

For the following comparison-group calculation, work in the category
$\Cat$ with the realization data specified in Section~\ref{sec:inputs}.

\begin{lemma}[Comparison group of the odd extensions]
\label{lem:group}
Let $d_1,\ldots,d_q\geq3$ be distinct odd integers. The tensor subcategory
generated by $\Q(-1),E_{d_1},\ldots,E_{d_q}$ has group
\begin{equation}\label{eq:group}
 \Ga^q\rtimes\Gm,
\end{equation}
where the additive coordinates have distinct weights $-d_j$,
with $t\in\Gm$ acting on $\Q(-1)$ as multiplication by $t$.
In particular, this group is connected and has dimension $q+1$.
\end{lemma}

\begin{proof}
First, each \eqref{eq:extension} is nonsplit as a rational mixed
Hodge structure. The extension class represented by
\eqref{eq:zetamatrix} is $\zeta(d)$ modulo $\tau^d\Q$
\cite[Section 2.3]{Dupont}. For odd $d$, every nonzero element of
$\tau^d\Q$ is purely imaginary, whereas $\zeta(d)$ is positive
real. A splitting in $\Cat$ would induce a rational Hodge splitting,
so each $E_d$ is also nonsplit in $\Cat$.

Let $G$ be the group of the indicated tensor subcategory, using the
Betti fibre functor. Bases adapted to \eqref{eq:extension} embed $G$
as a closed subgroup of $\Ga^q\rtimes\Gm$. The quotient on the
Tate line is $\Gm$: the different powers of the Tate object have
different Hodge types and no nonzero power is the unit. Thus
$G\to\Gm$ is surjective.

Write $U$ for its kernel. It is a closed subgroup of $\Ga^q$;
in characteristic zero such a subgroup is a vector subspace.
Because $U$ is abelian, conjugation on $U$ by two lifts of the same
element of $G/U=\Gm$ is identical. The quotient torus therefore acts
on $U$ without any choice of a Levi splitting. With the stated character
convention it acts on $\Q(-d_j)$ by $t^{d_j}$, and on
$\operatorname{Hom}(\Q(-d_j),\Q(0))$ by $t^{-d_j}$.
These are the distinct weights $-d_1,\ldots,-d_q$.
If the projection of $U$ to the
$j$th coordinate were zero, the representation on $E_{d_j}$ would
factor through the quotient $\Gm$. Representations of $\Gm$ are
semisimple, giving a splitting of \eqref{eq:extension}, a contradiction.

The weights are distinct. A subspace stable under this diagonal
torus is a direct sum of weight spaces. Since its projection onto
each one-dimensional weight space is nonzero, $U=\Ga^q$.
Surjectivity onto the torus now implies
$G=\Ga^q\rtimes\Gm$. The calculation is over $\Q$ and remains
valid after scalar extension to $\Qbar$.
\end{proof}

\subsection{The recalled numerical theorem and its alternative derivation}

We recall the numerical statement asserted in \cite[Theorem 1.1]{OZ};
this is input (Z) in the main theorem. Its antecedent as a consequence of
period-map injectivity is discussed in
\cite[Section 3.2, Conjectures 3.3 and 3.5]{Brown14}.
The statement is included here with attribution rather than as an original
transcendence result.

\begin{theorem}[Odd zeta independence, recalled input]
\label{thm:oddindependence}
The assertion of \cite[Theorem 1.1]{OZ} is that, for distinct odd
$d_1,\ldots,d_q\geq3$,
\begin{equation}\label{eq:oddindependence}
 \trdeg_{\Qbar}\Qbar(\pi,\zeta(d_1),\ldots,\zeta(d_q))=q+1.
\end{equation}
\end{theorem}

The following argument proves this assertion under (G), and provides an
alternative to invoking (Z) directly. It does not impose (G) on the direct
route of Section~\ref{sec:inputs}.

\begin{proof}[Alternative comparison proof]
The comparison torsor of Lemma~\ref{lem:group} is connected of
dimension $q+1$. The entries of the comparison matrices on the
generators generate exactly
\[
 K=\Qbar(\tau,\zeta(d_1),\ldots,\zeta(d_q)).
\]
Matrices on tensor constructions and subquotients have entries in
this same field: they are obtained using matrix products, inverses,
and changes of rational bases. Conversely, $\tau$ and every
$\zeta(d_j)$ already occur on the generators. Hence $K$ is the
field obtained by evaluating the coordinate ring of the torsor and
passing to its fraction field. Hypothesis (G) makes this evaluation
injective, so $\trdeg_{\Qbar}K=q+1$. Finally,
$\tau=2\pi i$ differs from $\pi$ by a nonzero algebraic factor.
\end{proof}

\subsection{From odd zeta values to the leading derivatives}

\begin{corollary}\label{cor:leading}
The family
\begin{equation}\label{eq:leadingfamily}
 \{\pi\}\ \cup\ \{\zeta'(-2m):m\geq1\}
\end{equation}
is algebraically independent over $\Qbar$, and all its members
belong to $M_0$.
\end{corollary}

\begin{proof}
For any finite set of indices, \eqref{eq:evenderivative} gives the
field equality
\[
 \Qbar(\pi,\zeta'(-2m):m\in I)
   =\Qbar(\pi,\zeta(2m+1):m\in I).
\]
Theorem~\ref{thm:oddindependence} gives the required
transcendence degree. Membership in $M_0$ follows from
\eqref{eq:Minclusions} and \eqref{eq:evenderivative}.
\end{proof}

\section{Logarithmic coefficients and all zeta derivatives}
\label{sec:jets}

\subsection{An explicit rank calculation}

Put
\begin{equation}\label{eq:coordinates}
 L=\log(2\pi),\qquad
 c_d=J_{1,d}=[z^d]\log(z\zeta(1+z)),\qquad
 \lambda_{n,d}=J_{-n,d}\quad(n,d\geq1).
\end{equation}

\begin{lemma}\label{lem:logindependence}
The family
\begin{equation}\label{eq:logfamily}
 \{L\}\ \cup\ \{c_d:d\geq1\}\ \cup\
 \{\lambda_{n,d}:n,d\geq1\}
\end{equation}
is algebraically independent over $M_0$.
\end{lemma}

\begin{proof}
We have $J_{0,1}=L$ and $J_{1,1}=\gamma_0$. In degree one, the
vectors for labels $0,1,-1,-2,\ldots$ in \eqref{eq:rankhyp} are
\[
 (e_0-e_1,1),\quad(e_1-e_0,1),\quad
 (e_{-n}-e_{1+n},1)\quad(n\geq1).
\]
Consider a finite linear relation. Its $e_{-n}$ coordinates force
all coefficients on negative labels to vanish. If the remaining
two coefficients are $u,v$, the $e_0$ coordinate gives $u-v=0$
and the last coordinate gives $u+v=0$. Therefore $u=v=0$.

For $d\geq2$, use the labels $1,-1,-2,\ldots$. The vectors
\[
 e_1+(-1)^d e_0,\qquad
 e_{-n}+(-1)^d e_{1+n}\quad(n\geq1)
\]
have disjoint supports and are linearly independent. Applying $(L_0)$
to arbitrary finite selections gives transcendence degree equal
to the number of selected coordinates in \eqref{eq:logfamily}.
\end{proof}

\subsection{Triangular coordinate changes}

If $F(z)=1+\sum_{r\geq1} f_rz^r$, formal logarithm gives
\begin{equation}\label{eq:triangularlog}
 [z^d]\log F=f_d+P_d(f_1,\ldots,f_{d-1}),
 \qquad P_d\in\Q[X_1,\ldots,X_{d-1}].
\end{equation}
Formal exponentiation gives the inverse triangular polynomial
change. Every use below is on a finite prefix, so no assertion about
infinite polynomial expressions is involved.

For the Stieltjes constants, \eqref{eq:stieltjes} and
\eqref{eq:triangularlog} yield
\begin{equation}\label{eq:stieltjestriangular}
 c_d=\frac{(-1)^{d-1}}{(d-1)!}\gamma_{d-1}
           +P_d^*(\gamma_0,\ldots,\gamma_{d-2}),
\end{equation}
where $P_d^*$ has rational coefficients. For instance,
\[
 c_1=\gamma_0,\qquad
 c_2=-\gamma_1-\frac{\gamma_0^2}{2},\qquad
 c_3=\frac{\gamma_2}{2}+\gamma_0\gamma_1+\frac{\gamma_0^3}{3}.
\]
Consequently, for every $N\geq0$,
\begin{equation}\label{eq:stieltjesfields}
 M_0(c_1,\ldots,c_{N+1})=M_0(\gamma_0,\ldots,\gamma_N),
\end{equation}
with an invertible triangular polynomial change of coordinates.

Now fix $n\geq1$. If $n$ is odd, set $\alpha_n=\zeta(-n)\in\Q^*$.
Then
\[
 \frac{\zeta(-n+z)}{\alpha_n}
   =1+\sum_{r\geq1}\frac{\zeta^{(r)}(-n)}{r!\alpha_n}z^r,
\]
and therefore
\begin{equation}\label{eq:oddtriangular}
 \lambda_{n,d}
   =\frac{\zeta^{(d)}(-n)}{d!\alpha_n}
          +P_{n,d}\bigl(\zeta'(-n),\ldots,
                              \zeta^{(d-1)}(-n)\bigr),
\end{equation}
with rational coefficients and nonzero diagonal coefficient.

If $n$ is even, set $\alpha_n=\zeta'(-n)\in M_0^*$. The zero is simple,
by \eqref{eq:evenderivative}, and
\[
 \frac{\zeta(-n+z)}{\alpha_n z}
  =1+\sum_{d\geq1}\frac{\zeta^{(d+1)}(-n)}{(d+1)!\alpha_n}z^d.
\]
Thus
\begin{equation}\label{eq:eventriangular}
 \lambda_{n,d}
  =\frac{\zeta^{(d+1)}(-n)}{(d+1)!\alpha_n}
       +Q_{n,d}\bigl(\zeta''(-n),\ldots,\zeta^{(d)}(-n)\bigr),
\end{equation}
where $Q_{n,d}$ has coefficients in $\Q(\alpha_n)\subset M_0$.
The first derivative is the removed leading coefficient and is
supplied by Corollary~\ref{cor:leading}.

\begin{proposition}[Relative independence]\label{prop:relative}
Over $M_0$, the following family is algebraically
independent:
\begin{equation}\label{eq:relativefamily}
 \begin{split}
 &\{L\}\cup\{\gamma_j:j\geq0\}\\
 &\qquad\cup\{\zeta^{(r)}(-n):n\geq1\text{ odd},\ r\geq1\}\\
 &\qquad\cup\{\zeta^{(r)}(-n):n\geq2\text{ even},\ r\geq2\}.
 \end{split}
\end{equation}
In particular, for distinct positive odd integers $n_1,\ldots,n_q$
and $N\geq0$,
\begin{equation}\label{eq:relativedegree}
 \trdeg_{M_0} M_0(S_0,S_{n_1},\ldots,S_{n_q},\gamma_0,\ldots,\gamma_N)
   =q+N+2.
\end{equation}
\end{proposition}

\begin{proof}
Enlarge any finite selection to finite prefixes of the series
involved. Equations \eqref{eq:stieltjestriangular},
\eqref{eq:oddtriangular}, and \eqref{eq:eventriangular} are invertible
triangular polynomial changes over $M_0$. Apply
Lemma~\ref{lem:logindependence}. For \eqref{eq:relativedegree}, use
$S_0=L/2$ and the rational affine changes
\eqref{eq:normalization} at odd $n$.
\end{proof}

\subsection{Combining the two sources of independence}

\begin{lemma}\label{lem:combine}
Let $F\subset E\subset\C$. If a family $A\subset E$ is
algebraically independent over $F$ and a family $B\subset\C$ is
algebraically independent over $E$, then $A\cup B$ is algebraically
independent over $F$.
\end{lemma}

\begin{proof}
A nonzero polynomial in finitely many variables of $A$ and $B$ can
be viewed as a polynomial in the $B$ variables with coefficients
in $F[A]$. Independence of $A$ ensures that a nonzero coefficient
remains nonzero in $E$. Independence of $B$ then prevents vanishing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use $F=\Qbar$ and $E=M_0$ in Lemma~\ref{lem:combine}. Take $A$ to be
\eqref{eq:leadingfamily}, independent inside $M_0$ by
Corollary~\ref{cor:leading}, and $B$ to be
\eqref{eq:relativefamily}, independent over $M_0$ by
Proposition~\ref{prop:relative}. Their union is exactly
\eqref{eq:derivativefamily}, proving its independence.

For each $n\geq1$, replace $\zeta'(-n)$ by
$S_n=-\zeta'(-n)-H_n\zeta(-n)$. Since $H_n\zeta(-n)\in\Q$,
these are invertible rational affine changes. Replace $L$ by
$S_0=L/2$. This gives \eqref{eq:mainfamily}. The coordinate
$\gamma_0=S_{-1}$ occurs once. Corollary~\ref{cor:core} follows
by counting the indicated finite subfamily.
\end{proof}

\begin{corollary}[Finite derivative blocks]\label{cor:finitejets}
Let $N\geq0$, let
$A\subset\Z_{>0}$ be finite, and choose $R_n\geq1$ for each
$n\in A$. Then
\begin{equation}\label{eq:finitederivatives}
 \begin{split}
 &\trdeg_{\Qbar}\Qbar\bigl(
       \pi,L,\gamma_0,\ldots,\gamma_N,
       \zeta^{(r)}(-n):n\in A,\ 1\leq r\leq R_n\bigr)\\
 &\hspace{4em}=N+3+\sum_{n\in A}R_n.
 \end{split}
\end{equation}
The same degree holds after replacing $L$ by $S_0$ and every
$\zeta'(-n)$ in the list by $S_n$.
\end{corollary}

\begin{proof}
The displayed family has $2+(N+1)+\sum_{n\in A}R_n$ members.
Apply Theorem~\ref{thm:main}; the stated replacements are invertible
rational affine changes by \eqref{eq:normalization}.
\end{proof}

\subsection{Exact equivalence of the numerical assertions}
\label{subsec:input-equivalence}

Fixing the field $M_0$ also gives a converse to the main argument.
It recovers the complete rank formula, including both members of
reflection orbits and arbitrary finite selections across degrees.

\begin{proposition}[Exact equivalence of the numerical assertions]
\label{prop:input-equivalence}
The joint independence assertion of Theorem~\ref{thm:main} is
equivalent to the conjunction of \textup{(Z)} and $(L_0)$.
\end{proposition}

\begin{proof}
The forward implication from (Z) and $(L_0)$ is the proof of
Theorem~\ref{thm:main}: the leading derivatives supply the independent
coordinates inside $M_0$, and the logarithmic rank supplies the remaining
independent coordinates over $M_0$.

Conversely, assume the joint independence assertion in
\eqref{eq:derivativefamily}. Its subfamily
\[
 A=\{\pi\}\cup\{\zeta'(-2m):m\geq1\}
\]
is algebraically independent, and \eqref{eq:evenderivative} gives
\begin{equation}\label{eq:Mzero-leading-field}
 \Qbar(A)=M_0.
\end{equation}
For any finite set of positive integers $m$, the same
functional-equation identity gives equality of the two fields
generated respectively by $\pi,\zeta'(-2m)$ and by
$\pi,\zeta(2m+1)$. Their transcendence degree is the number of
these generators. This proves (Z).

Let $B$ be the complementary subfamily of
\eqref{eq:derivativefamily}, namely the family
\eqref{eq:relativefamily}. Joint independence of $A\cup B$ implies
that $B$ is algebraically independent over $\Qbar(A)=M_0$:
clearing the finitely many denominators in any supposed relation
over $M_0$ would give a nonzero polynomial relation in a finite
subfamily of $A\cup B$.
The invertible triangular changes
\eqref{eq:stieltjestriangular}, \eqref{eq:oddtriangular}, and
\eqref{eq:eventriangular}, applied on finite prefixes, therefore
show that
\begin{equation}\label{eq:free-log-Mzero}
 \{L\}\cup\{J_{1,d}:d\geq1\}
       \cup\{J_{-n,d}:n\geq1,\ d\geq1\}
\end{equation}
is algebraically independent over $M_0$.

To recover the rank assertion for arbitrary labels, put
\begin{equation}\label{eq:intrinsic-free-coordinates}
 t=\frac{L+\gamma_0}{2},\qquad
 x_{n,1}=J_{-n,1}-t\quad(n\geq0),\qquad
 x_{n,d}=J_{-n,d}\quad(n\geq0,\ d\geq2).
\end{equation}
The family $\{t\}\cup\{x_{n,d}:n\geq0,\ d\geq1\}$ is
algebraically independent over $M_0$. Indeed,
$J_{0,1}=L$ and $J_{1,1}=\gamma_0$ give the invertible change
\[
 L=t+x_{0,1},\qquad \gamma_0=t-x_{0,1},\qquad
 J_{-n,1}=t+x_{n,1}\quad(n\geq1).
\]
For $d\geq2$, Lemma~\ref{lem:normalized-functional-equation}
gives
$J_{0,d}=(-1)^dJ_{1,d}+b_{0,d}$, an invertible affine change
over $M_0$. Thus the assertion follows from
\eqref{eq:free-log-Mzero}, again on finite collections of
coordinates.

In these coordinates every integer label is accounted for by
\begin{align}
 J_{-n,1}&=x_{n,1}+t,&
 J_{n+1,1}&=-x_{n,1}+t-H_n,
       &&n\geq0,\label{eq:all-degree-one-labels}\\
 J_{-n,d}&=x_{n,d},&
 J_{n+1,d}&=(-1)^dx_{n,d}-(-1)^db_{n,d},
       &&n\geq0,\ d\geq2.\label{eq:all-higher-labels}
\end{align}
All offsets lie in $M_0$. The coefficient vectors of the linear
parts in degree one are identified with
\[
 (e_{-n}-e_{n+1},1),\qquad(e_{n+1}-e_{-n},1)
\]
by sending the independent orbit directions
$e_{-n}-e_{n+1}$ to the $x_{n,1}$ directions and the last
coordinate to the $t$ direction. For $d\geq2$ they are identified
with
\[
 e_{-n}+(-1)^de_{n+1},\qquad
 e_{n+1}+(-1)^de_{-n}
\]
by sending the first vector of each orbit to the $x_{n,d}$
direction. Thus these are exactly the vectors in
\eqref{eq:rankhyp}, up to linear identifications preserving rank.
The sets of independent variables used by different degrees are
disjoint.

Finally, finitely many affine linear forms in algebraically
independent variables over a field have transcendence degree
equal to the rank of their coefficient matrix. To see this,
choose a basis of the row space; the corresponding independent
linear forms extend to an invertible linear change of the
finitely many variables involved, and all remaining forms are
affine combinations of them. Applying this fact to
\eqref{eq:all-degree-one-labels}--\eqref{eq:all-higher-labels}
proves \eqref{eq:rankhyp} for every finite choice of the $I_d$.
The matrices have algebraic entries, so their ranks over $M_0$
and over $\Qbar$ agree. This proves $(L_0)$ in its full stated
form, and finishes the converse.
\end{proof}

\begin{remark}[The common degree-one coordinate]
Let $q_d$ be the number of reflection orbits $\{k,1-k\}$ that meet
$I_d$. The right side of \eqref{eq:rankhyp} is
\[
 \sum_{d\geq1}q_d+\varepsilon,\qquad
 \varepsilon=
 \begin{cases}
 1,&\text{$I_1$ contains both labels of at least one orbit},\\
 0,&\text{otherwise}.
 \end{cases}
\]
A complete degree-one orbit recovers the coordinate
$t=(L+\gamma_0)/2$; several such orbits recover the same coordinate.
The converse in Proposition~\ref{prop:input-equivalence} is specifically
over $M_0$. It does not assert the rank formula over an arbitrary larger
field, where additional coefficients may already belong to the base.
\end{remark}

\subsection{Purely transcendental fields and their coordinates}
\label{subsec:coordinate-fields}

Define
\begin{equation}\label{eq:Kdefinition}
 \mathcal B_{\log}
   =\{L\}\cup\{\gamma_j:j\geq0\}
        \cup\{\lambda_{n,d}:n,d\geq1\},
 \qquad \mathcal K=M_0(\mathcal B_{\log}).
\end{equation}
The field identities below follow from the classical reflection formulas
and the finite triangular changes. The relative transcendence-basis
assertions use $(L_0)$; the absolute assertions additionally use (Z).

\begin{proposition}[Coordinate fields and pure transcendence]
\label{prop:coordinate-fields}
One has
\begin{align}
 \mathcal K
 &=M_0(J_{k,d}:k\in\Z,\ d\geq1),\label{eq:Kalllogs}\\
 &=M_0\bigl(L,\gamma_j,\zeta^{(r)}(-n):j\geq0,\ n,r\geq1\bigr),
       \label{eq:Krelativejets}\\
 &=\Qbar\bigl(\pi,L,\gamma_j,\zeta^{(r)}(-n):
                     j\geq0,\ n,r\geq1\bigr),\label{eq:Kabsolutejets}\\
 &=\Qbar\bigl(\pi,S_m,\gamma_j,\zeta^{(r)}(-n):
                 m,j\geq0,\ n\geq1,\ r\geq2\bigr).
       \label{eq:Kstirlingjets}
\end{align}
The extension $\mathcal K/M_0$ is purely transcendental, with
transcendence basis $\mathcal B_{\log}$ or, equivalently, the relative
derivative family \eqref{eq:relativefamily}.
The extension $\mathcal K/\Qbar$ is purely transcendental, with
transcendence basis \eqref{eq:derivativefamily} or
\eqref{eq:mainfamily}.
\end{proposition}

\begin{proof}
The identities \eqref{eq:stieltjesfields} replace the $c_d=J_{1,d}$
by the Stieltjes constants on every finite prefix. The reflection
identities \eqref{eq:normalized-FE} recover $J_{0,d}$ for $d\geq2$
and the coefficients at all positive integers from $L$, the $c_d$,
and the $\lambda_{n,d}$. Their higher-degree offsets lie in $M_0$,
and the degree-one sum is $L+\gamma_0-H_n$.
Conversely, $L=J_{0,1}$ and formal exponentiation recovers every
$\gamma_j$ from the $J_{1,d}$. This proves \eqref{eq:Kalllogs}.

For odd $n\geq1$ and $D\geq1$, the triangular changes give
\[
 M_0(\lambda_{n,1},\ldots,\lambda_{n,D})
 =M_0(\zeta'(-n),\ldots,\zeta^{(D)}(-n)).
\]
For even $n\geq2$, the removed leading coefficient
$\zeta'(-n)$ is already a nonzero element of $M_0$, and
\[
 M_0(\lambda_{n,1},\ldots,\lambda_{n,D})
 =M_0(\zeta''(-n),\ldots,\zeta^{(D+1)}(-n)).
\]
Taking unions of finite prefixes gives \eqref{eq:Krelativejets}.
The classical field equality \eqref{eq:Mzero-leading-field} then
gives \eqref{eq:Kabsolutejets}; the affine changes
$S_0=L/2$ and \eqref{eq:normalization} give \eqref{eq:Kstirlingjets}.

Lemma~\ref{lem:logindependence} and the Stieltjes triangular change
show that $\mathcal B_{\log}$ is independent over $M_0$.
Proposition~\ref{prop:relative} gives the alternative relative basis.
The leading family in \eqref{eq:leadingfamily} is independent over
$\Qbar$ and generates $M_0$; joining it to the relative derivative
basis yields \eqref{eq:derivativefamily}.
The affine changes give \eqref{eq:mainfamily}.
Each displayed independent family generates the relevant field, so
the corresponding extension is purely transcendental.
\end{proof}

The resulting tower is
\[
 \Qbar\ \subset\
 M_0=\Qbar\bigl(\pi,\zeta'(-2),\zeta'(-4),\ldots\bigr)
 \ \subset\ \mathcal K=M_0(\mathcal B_{\log}).
\]
The first derivatives at negative even integers are coordinates of
the base field. They are therefore omitted from a relative basis
over $M_0$ and included in the absolute basis over $\Qbar$.

\subsection{The field of ordinary periods}

Write $\mathcal P_{\rm ord}$ for the fraction field of the ring of
ordinary periods in the sense of Kontsevich and Zagier. We use
\[
  M_0\subset\mathcal P_{\rm ord}\subset\mathcal P.
\]
The first inclusion follows from the usual integrals for $\pi$ and
the zeta values. For example, expanding $(1-x_1\cdots x_k)^{-1}$ and
integrating over the unit $k$-cube gives $\zeta(k)$ for $k\geq2$.
The second inclusion is the one explained in the introduction to
\cite{XXIX}, using \cite[Theorem 12.2.1 and Lemma 12.2.4]{HMS} and
\cite[Proposition 37.2]{XXIX}. Write $\overline F$ for the algebraic
closure in $\C$ of a subfield $F\subset\C$.

\begin{proposition}[Separation from the period field]\label{prop:periodfield}
The family \eqref{eq:relativefamily} is algebraically independent
over $\overline{\mathcal P}$. Moreover
\begin{equation}\label{eq:periodintersection}
 \mathcal K\cap\overline{\mathcal P}
 =\mathcal K\cap\overline{\mathcal P_{\rm ord}}=M_0 .
\end{equation}
Among the $S_n$, the members of $\mathcal P_{\rm ord}$ are precisely
$S_{-k}$ for $k\geq2$ and $S_{2m}$ for $m\geq1$.
The remaining $S_n$ are jointly algebraically independent over
$\overline{\mathcal P}$.
\end{proposition}

\begin{proof}
Use the rank theorem over $\mathcal P$ itself in the row calculation
of Lemma~\ref{lem:logindependence}. The same triangular changes used
in Proposition~\ref{prop:relative} give independence over $\mathcal P$,
which persists over an algebraic extension. Let $\mathcal B$ be
\eqref{eq:relativefamily}. A rational expression $f/g$ over $M_0$ in
a finite subset of $\mathcal B$ which equals $c\in\overline{\mathcal P}$
satisfies the polynomial identity $f=cg$ by independence. Comparing
one nonzero coefficient of $g$ gives $c\in M_0$. Apply
Proposition~\ref{prop:coordinate-fields}. The last assertion follows
from \eqref{eq:negativeS}, \eqref{eq:normalization} and \eqref{eq:Seven}.
\end{proof}

All logarithms of nonzero algebraic numbers are in $\mathcal P$.
Indeed a path integral of $dx/x$ from $1$ to an algebraic endpoint
is a relative period, and changing the path adds a multiple of
$\tau=2\pi i$. Consequently, for any nonconstant rational function
$R$ over $\overline{\mathcal P}$ in a finite subfamily of
\eqref{eq:relativefamily}, both its value and the exponential of its
value are transcendental. In particular this gives the transcendence
of $e^{S_1}$ directly from the full period-field rank input.
Section~\ref{sec:exponentials} will deal also with the indices for
which $S_n$ itself belongs to $M_0$.

\subsection{Absolute rank of logarithmic coefficients}

For finite selections $I_d$ as in \eqref{eq:rankhyp}, let $q_d$ count
the reflection orbits represented in degree $d$ and let $C$ be the
set of degrees in which at least one orbit is represented twice.
Put $\xi=L+\gamma_0$. For a complete pair define
\[
 D_{n,1}=J_{-n,1}+J_{n+1,1}+H_n,\qquad
 D_{n,d}=\frac{d(J_{-n,d}-(-1)^dJ_{n+1,d})+H_n^{(d)}}{\eta_{n,d}}
 \quad(d\geq2).
\]
Thus $D_{n,1}=\xi$ and $D_{n,d}=\zeta(d)$ for $d\geq2$.

\begin{theorem}[Absolute logarithmic rank]\label{thm:abslogs}
The transcendence degree over $\Qbar$ of the selected coefficients is
\begin{equation}\label{eq:abslogs}
 \sum_{d\geq1}q_d+
 \#\{d\in C:d\text{ odd}\}+
 \mathbf 1_{\{C\text{ contains an even degree}\}} .
\end{equation}
The field of \emph{all} the $J_{k,d}$ over $\Qbar$ has index two
in $\mathcal K$. Adjoining $\pi$ gives $\mathcal K$.
\end{theorem}

\begin{proof}
Keep one coefficient per represented orbit in each degree. Each
second coefficient may be replaced by $D_{n,d}$ using an invertible
rational affine change. The retained coefficients are independent
over $M_0(\xi)$ by \eqref{eq:intrinsic-free-coordinates}--%
\eqref{eq:all-higher-labels}, since each involves its own $x_{n,d}$
with nonzero coefficient. Among the additional coordinates, degree
one contributes $\xi$ when present, and each higher odd degree
contributes a distinct odd zeta value. The even degrees give nonzero
rational multiples of powers of $\pi^2$. Independence of $\xi$ over
$M_0$ and (Z) give \eqref{eq:abslogs}.

For all labels together the field is generated freely by
\[
 \pi^2,\quad \zeta(3),\zeta(5),\ldots,\quad \xi,\quad
 J_{-n,d}\quad(n\geq0,\ d\geq1).
\]
Indeed degree two recovers $\zeta(2)$ and the reflection formulas
recover the omitted coefficients. Adjoining $\pi$ now gives
\eqref{eq:Kalllogs}. The coordinate $\pi^2$ is not a square in this
rational function field, as its order at the corresponding coordinate
hyperplane is one.
\end{proof}

\section{All algebraic relations among the integer-indexed constants}
\label{sec:relations}

Put $Y=S_{-2}=\zeta(2)=\pi^2/6$, and for $m\geq1$ define the
nonzero rational numbers
\begin{equation}\label{eq:ab}
 u_m=\frac{(-1)^{m+1}B_{2m}\,24^m}{2(2m)!},\qquad
 v_m=\frac{(-1)^{m+1}2\cdot24^m}{(2m)!}.
\end{equation}
Euler's evaluation of $\zeta(2m)$ and
\eqref{eq:Seven} give the unconditional identities
\begin{equation}\label{eq:negativeidentities}
 S_{-2m}=u_mY^m,\qquad
 S_{-(2m+1)}=v_mY^mS_{2m}.
\end{equation}
Here $u_1=1$, so the first identity is tautological for $m=1$.
For example,
\begin{equation}\label{eq:examplesrelations}
 S_{-4}=\frac25Y^2,\qquad
 S_{-3}=24YS_2,\qquad
 S_{-5}=-48Y^2S_4.
\end{equation}

\begin{theorem}[Complete relation ideal]\label{thm:ideal}
Let
\[
 R=\Qbar[X_n:n\in\Z],\qquad
 \mathrm{ev}:R\longrightarrow\C,\quad X_n\longmapsto S_n.
\]
Then $\ker(\mathrm{ev})$ is generated by
\begin{align}
 X_{-2m}-u_mX_{-2}^{\,m},&\qquad m\geq2,\label{eq:evenideal}\\
 X_{-(2m+1)}-v_mX_{-2}^{\,m}X_{2m},&\qquad m\geq1.
 \label{eq:oddideal}
\end{align}
Equivalently,
\begin{equation}\label{eq:polynomialring}
 \Qbar[S_n:n\in\Z]
 \cong\Qbar[\mathsf Y,Z_{-1},Z_0,Z_1,\ldots],
\end{equation}
where the right side is a polynomial ring and the isomorphism sends
$\mathsf Y$ to $S_{-2}$ and $Z_n$ to $S_n$ for $n\geq-1$.
\end{theorem}

\begin{proof}
Corollary~\ref{cor:core} shows that
$\pi,S_{-1},S_0,S_1,\ldots$ are independent. Replacing $\pi$
by $Y=\pi^2/6$ preserves independence: substitution of $T^2/6$
for an indeterminate $Y$ is an injective homomorphism of polynomial
rings. Hence $Y,S_{-1},S_0,S_1,\ldots$ are independent.

Let $I$ be the ideal generated by \eqref{eq:evenideal} and
\eqref{eq:oddideal}. The identities \eqref{eq:negativeidentities}
show that $I\subset\ker(\mathrm{ev})$. Modulo $I$, eliminate
every $X_n$ with $n\leq-3$ using its corresponding relation.
The quotient is the polynomial ring in $X_{-2}$ and the $X_n$
with $n\geq-1$: each eliminated variable has an explicit polynomial
expression involving only these remaining variables.

If a polynomial evaluates to zero, its reduced polynomial in
the remaining variables vanishes at
$Y,S_{-1},S_0,S_1,\ldots$. Their independence forces that reduced
polynomial to be zero. Thus $\ker(\mathrm{ev})\subset I$, proving
the assertion. Every polynomial uses only finitely many variables,
so the argument applies without change to this infinite polynomial
ring.
\end{proof}

\begin{corollary}[Mu\~noz-P\'erez-Marco conjecture]
\label{cor:alltranscendence}
Every $S_n$, $n\in\Z$, is
transcendental. More generally, if $F\subset\Z$ is finite and
$\alpha_n\in\Qbar$ are not all zero, then
\begin{equation}\label{eq:lineartranscendence}
 \sum_{n\in F}\alpha_n S_n
\end{equation}
is transcendental. In particular, $\{1\}\cup\{S_n:n\in\Z\}$ is
linearly independent over $\Qbar$.
\end{corollary}

\begin{proof}
In the polynomial coordinates of \eqref{eq:polynomialring}, the
$S_n$ are nonzero rational multiples of distinct nonconstant
monomials: $Z_n$ for $n\geq-1$, $Y^m$ for negative even indices,
and $Y^mZ_{2m}$ for negative odd indices at most $-3$.
Thus \eqref{eq:lineartranscendence} is represented by a nonconstant
polynomial. If its value were an algebraic number $\beta$,
subtracting $\beta$ would give a nonzero polynomial relation in
the independent coordinates, a contradiction.
\end{proof}

\begin{corollary}[Symmetric finite blocks]\label{cor:blocks}
For every $N\geq2$,
\begin{equation}\label{eq:symmetricblock}
 \trdeg_{\Qbar}\Qbar(S_{-N},\ldots,S_N)=N+3.
\end{equation}
For the two smaller blocks,
\[
 \trdeg_{\Qbar}\Qbar(S_0)=1,\qquad
 \trdeg_{\Qbar}\Qbar(S_{-1},S_0,S_1)=3.
\]
\end{corollary}

\begin{proof}
The block contains the $N+3$ independent numbers
$Y,S_{-1},S_0,\ldots,S_N$. Every other member is a polynomial in
these by \eqref{eq:negativeidentities}; when a negative odd index
$-(2m+1)$ occurs in the block, its required positive index $2m$
also occurs. The two smaller cases follow directly from the
corresponding subfamilies of Theorem~\ref{thm:main}.
\end{proof}

\subsection{Arbitrary index sets and degrees of missing constants}

Write $k=\Qbar$ and $K_F=k(S_i:i\in F)$ for $F\subseteq\Z$.
The indices $2m$ and $-2m-1$ form a pair for each $m\geq1$.
Record the indices outside the pairs, the negative even indices,
and the pairs met or completed by $F$ as follows.
\begin{align*}
 I&=F\cap\{-1,0,1,3,5,\ldots\},&
 E&=\{m\geq1:-2m\in F\},\\
 P&=\{m\geq1:F\cap\{2m,-2m-1\}\ne\varnothing\},&
 D&=\{m\geq1:\{2m,-2m-1\}\subseteq F\}.
\end{align*}
Put $d=\gcd(E\cup D)$, with $\gcd\varnothing=0$. For $m\in P$ take
\[
 T_m=\begin{cases}
 S_{2m},&2m\in F,\\
 S_{-2m-1}/v_m=Y^mS_{2m},&2m\notin F.
 \end{cases}
 \qquad B_F=k\bigl(\{S_i:i\in I\}\cup\{T_m:m\in P\}\bigr).
\]

\begin{theorem}[Fields generated by arbitrary subfamilies]\label{thm:finite}
The displayed generators of $B_F$ together with $\pi$ are algebraically
independent over $k$, and
\[
 K_F=\begin{cases} B_F,&d=0,\\ B_F(Y^d),&d>0.\end{cases}
\]
For finite $F$ one has
\begin{equation}\label{eq:arbitrary-rank}
 \trdeg_k K_F=|I|+|P|+\mathbf{1}_{d>0}
 =|F|-\max\{0,|E|+|D|-1\}.
\end{equation}
If $d=0$, then $K_F$ is relatively algebraically closed in $\mathcal K$
and $\pi$ is transcendental over $K_F$. If $d>0$, the relative algebraic
closure of $K_F$ in $\mathcal K$ is $K_F(\pi)$, a cyclic extension
of degree $2d$.

For $j\notin F$, the number $S_j$ is algebraic over $K_F$ precisely
when $d>0$ and either $j=-2m$ for $m\geq1$ or $j$ completes a pair indexed by
$m\in P$. In both cases
\begin{equation}\label{eq:missing-degree}
 [K_F(S_j):K_F]=d/\gcd(d,m).
\end{equation}
\end{theorem}

\begin{proof}
In the transcendence basis \eqref{eq:mainfamily} of $\mathcal K/k$,
replace $S_{2m}$ by $T_m$ for $m\in P$. This rescales distinct
variables by nonzero elements of $k(\pi)$ and is invertible over
that field. Independence and generation follow on finite selections.
Each $m\in E$ supplies $Y^m$ directly, and each $m\in D$ supplies
it as $S_{-2m-1}/(v_mS_{2m})$. Conversely these powers and the
generators of $B_F$ recover every $S_i$ with $i\in F$ by
\eqref{eq:negativeidentities}.
The subgroup of $\Z$ generated by $E\cup D$ is $d\Z$, so for $d>0$
a finite product of integral powers recovers $Y^d$. This proves the
field formula. Counting the independent generators gives
\eqref{eq:arbitrary-rank}, since $|F|=|I|+|P|+|E|+|D|$ for finite $F$.

If $d>0$, then $X^{2d}-6^dY^d$ is Eisenstein at the indeterminate
$Y^d$ in $B_F[Y^d]$. All its roots are multiples of $\pi$ by roots
of unity in $k$, giving the cyclic extension claimed. For every $d$,
$\mathcal K$ is purely transcendental over $B_F(\pi)$ by the preceding
change of basis, and for $d=0$ it is also purely transcendental over
$K_F$. A field is relatively algebraically closed in a rational
function field over it, which proves the assertions on relative
algebraic closure.

An absent negative even index or a missing member of a represented
pair gives a nonzero $K_F$-multiple of $Y^m$ or $Y^{-m}$.
For $d=0$ this is transcendental. Otherwise adjoining it gives
$B_F(Y^{\gcd(d,m)})$, proving \eqref{eq:missing-degree} by the
degree formula for $\pi$ over each of the two fields. Any other
missing index involves a fresh basis element, possibly multiplied
by a nonzero factor in $k(\pi)$, and is transcendental even over
$B_F(\pi)$.
\end{proof}

For example $F=\{-4,-6\}$ gives $K_F=k(Y)$, whereas
$F=\{-4,-8\}$ gives $K_F=k(Y^2)$. The two fields have the same
transcendence degree, but $S_{-2}$ belongs to the first and is
quadratic over the second.

\subsection{Simultaneous linear combinations}

Let $C=(c_{in})$ have $s$ rows over $k$, with columns indexed by
$n\in\Z$ and only finitely many nonzero entries. Put
$U_i=\sum_n c_{in}S_n$. With $Z_j=S_j$ for $j\geq-1$, write
\[
 U=A(Y)Z+b(Y),\qquad b_i(T)=\sum_{m\geq1}u_m c_{i,-2m}T^m.
\]
The column $A_j(T)$ is $C_j$ unless $j=2m\geq2$, in which case
it is $C_{2m}+v_mT^m C_{-2m-1}$. Omit zero columns of $A$ and
the corresponding entries of $Z$.

\begin{theorem}[Rank and equations of linear combinations]\label{thm:linear}
Put $r=\operatorname{rank}_k C$ and
$\rho=\operatorname{rank}_{k(T)} A(T)$. Then
\begin{equation}\label{eq:linear-rank}
 \trdeg_k k(U_1,\ldots,U_s)=\min\{r,\rho+1\}.
\end{equation}
The parameter $Y$ is algebraic over $k(U)$ exactly when $\rho<r$.

For a nonzero $\rho$-rowed minor $\Delta(T)=\det A_{I,J}(T)$,
put $M=A_{I,J}(T)$ and, in indeterminates $T,V_1,\ldots,V_s$, set
\[
 h_i=\Delta(T)(V_i-b_i(T))-
 A_{i,J}(T)\operatorname{adj}(M)(V_I-b_I(T)),\qquad i\notin I.
\]
When $\rho=0$, take $\Delta=1$ and $h_i=V_i-b_i(T)$. The full
ideal of relations among the $U_i$ is
\begin{equation}\label{eq:linear-elimination}
 \bigl((h_i:i\notin I):\Delta^\infty\bigr)\cap k[V_1,\ldots,V_s],
\end{equation}
where saturation permits multiplication by any power of $\Delta$.
\end{theorem}

\begin{proof}
Over $k(Y)$, the independent variables $Z_j$ give
$\trdeg_{k(Y)}k(Y,U)=\rho$ by row reduction. Thus
$\trdeg_k k(Y,U)=\rho+1$. The upper bound
$\trdeg_k k(U)\leq r$ is immediate. If $\rho=r$, these observations
force equality and transcendence of $Y$ over $k(U)$.

If $\rho<r$, retain $r$ independent rows of $C$. This preserves
$k(U)$ and both ranks. A nonzero polynomial vector $w(T)$ in the
left kernel of the retained matrix $A(T)$ gives
\[
 w(Y)^{\mathsf t}(U-b(Y))=0.
\]
The polynomial $w(T)^{\mathsf t}(U-b(T))$ in $k(U)[T]$ is nonzero.
Otherwise a nonzero coefficient vector of $w$ would give an affine
relation over $k$ among the retained $U_i$, contrary to row
independence and Corollary~\ref{cor:alltranscendence}. Hence $Y$
is algebraic over $k(U)$, proving \eqref{eq:linear-rank}.

Return to all $s$ rows. After inverting $\Delta$, the equations
$h_i=0$ express every $V_i$ outside $I$ in terms of $T,V_I$.
They hold at $Y,U$ because the rows indexed by $I$ span the row
space over $k(T)$. Since $Y,U_I$ are algebraically independent,
the localized quotient $k[T,V_I,1/\Delta]$ embeds under evaluation.
Contracting to $k[T,V]$ gives the saturated ideal, and contracting
once more to $k[V]$ proves \eqref{eq:linear-elimination}.
\end{proof}

For instance, take $U_1=S_2$ and $U_2=S_{-3}/24+S_{-2N}/u_N$
with $N\geq2$. They are independent by \eqref{eq:linear-rank},
and $Y$ has degree $N$ over their field. Indeed its equation is
$T^N+U_1T-U_2=0$, irreducible by linearity in the indeterminate
$U_2$ and Gauss's lemma.

\subsection{Classical dimension bounds and multihomogeneous relations}

The next two results use only the classical identities of Section~\ref{sec:classical}
and the transcendence of $\pi$ \cite[Section 10.1]{HW}. They concern the
odd zeta values and their normalized counterparts simultaneously.
Throughout this subsection $k=\Qbar$ and $Y=S_{-2}=\pi^2/6$.

\begin{theorem}[Unconditional dimension bounds]\label{thm:bounds}
For finite $M\subseteq\Z_{>0}$ let
\[
 V=\Span_k\{S_{2m}:m\in M\},\qquad
 W=\Span_k\{S_{-2m-1}:m\in M\}.
\]
Put $r=\dim_k V$, $s=\dim_k W$, $h=\dim_k(V+W)$, and
$d=\dim_k(V\cap W)=r+s-h$. Then
\begin{equation}\label{eq:unconditional-intersection-bound}
 |M|\leq rs-\binom{d+1}{2}.
\end{equation}
In particular,
\[
 rs\geq |M|,\qquad \binom h2\geq |M|.
\]
If $M$ is dissociated, meaning that $\sum_{m\in M}\epsilon_m m=0$
with $\epsilon_m\in\{-1,0,1\}$ forces all $\epsilon_m=0$, and
$M\ne\varnothing$, then $h\geq |M|+1$.
\end{theorem}

\begin{proof}
For $M=\varnothing$ all four dimensions are zero and the assertions
hold. Assume henceforth that $M$ is nonempty. The number
$Y=\pi^2/6$ is transcendental over $k=\Qbar$. Form the
finite-dimensional $k(Y)$-vector space
\[
 E=\Span_{k(Y)}(V+W)
\]
and fix a basis $e_1,\ldots,e_\ell$ of $E$. Each nonzero $w\in E$
has a unique expression
$w=\sum_{i=1}^{\ell}f_i(Y)e_i$ with $f_i(T)\in k(T)$. Define its
coordinate order by
\[
 \nu(w)=\min_{f_i\ne0}\operatorname{ord}_{T=0}f_i(T).
\]
All orders here are taken in rational-function coordinates on $E$.
Vectors of distinct coordinate orders are linearly independent over
$k$: in a putative nontrivial relation, a coordinate attaining the
strictly smallest order cannot cancel. Moreover,
\[
 \nu(cY^m w)=m+\nu(w)\qquad(c\in k^\times).
\]

All the paired values are nonzero by \eqref{eq:Seven}. Write
\[
 A=\{\nu(S_{2m}):m\in M\},\qquad
 B=\{\nu(S_{-2m-1}):m\in M\}.
\]
The independence observation gives
$|A|\leq r$, $|B|\leq s$, and $|A\cup B|\leq h$.
The classical identities \eqref{eq:negativeidentities} imply
\[
 \nu(S_{-2m-1})-\nu(S_{2m})=m.
\]
Consequently each $m\in M$ determines a distinct ordered pair
$(a,b)\in A\times B$ with $b>a$.

Let $a=|A|$, $b=|B|$, and $c=|A\cap B|$. Among the $ab$ ordered
pairs, the $c$ diagonal pairs and one orientation of each pair of
distinct elements of $A\cap B$ have nonpositive difference. Thus
\[
 |M|\leq ab-\binom{c+1}{2}
 \leq F_h(a,b),\qquad
 F_h(x,y)=xy-\binom{\max\{0,x+y-h\}+1}{2},
\]
where the second inequality uses $c\geq a+b-h$.
For integers $0\leq x<h$ and $0\leq y\leq h$,
\[
 F_h(x+1,y)-F_h(x,y)=
 \begin{cases}
 y,&x+y<h,\\
 h-x-1,&x+y\geq h.
 \end{cases}
\]
Both expressions are nonnegative, and the same holds upon interchanging
$x$ and $y$. Since $a\leq r\leq h$ and $b\leq s\leq h$, we obtain
\[
 |M|\leq F_h(r,s)=rs-\binom{d+1}{2},
\]
which proves \eqref{eq:unconditional-intersection-bound} and hence
$rs\geq|M|$.

There is also a simple graph with vertex set $A\cup B$ and one edge
for each $m$, joining the two coordinate orders of its paired values.
The positive and distinct edge differences $m$ ensure that there are
no loops or repeated edges. Therefore
\[
 |M|\leq\binom{|A\cup B|}{2}\leq\binom h2.
\]
A cycle would give a signed sum of distinct elements of $M$ equal
to zero. When $M$ is dissociated this graph is a forest, and a
nonempty forest with $|M|$ edges has at least $|M|+1$ vertices.
This gives the final assertion.
\end{proof}

For $M=\{1,\ldots,N\}$ at least one of the two spans has dimension
at least $\sqrt N$. For $M=\{2^i:0\leq i<N\}$ their sum has
dimension at least $N+1$ when $N\geq1$.

\begin{proposition}[Unconditional multihomogeneous relations]\label{prop:homogeneous}
Let $R=k[X_n:n\in\Z]$, and let $\mathrm{ev}:R\longrightarrow\mathbb C$
be evaluation at $X_n=S_n$. Define the ideal
\[
 I_{\mathrm{cl}}=
 \bigl(X_{-2m}-u_mX_{-2}^{m}:m\geq2\bigr)
 +\bigl(X_{-2m-1}-v_mX_{-2}^{m}X_{2m}:m\geq1\bigr),
\]
where $u_m,v_m\in\Q^\times$ are the classical constants in
\eqref{eq:negativeidentities}.
Give $R$ the multigrading with independent degree vectors
$e_j$, $j\geq-1$, by
\[
 \deg X_j=e_j\quad(j\geq-1),\qquad
 \deg X_{-2m}=0,\qquad
 \deg X_{-2m-1}=e_{2m}\quad(m\geq1).
\]
Then $I_{\mathrm{cl}}$ is the largest multigraded ideal contained
in $\ker\mathrm{ev}$, independently of \textup{(Z)} and $(L_0)$.

In particular, for a finite set $M$ of positive integers and
nonnegative integers $a_m$, the $k$-span of
\[
 \prod_{m\in M} S_{2m}^{a_m-j_m}
          (S_{-2m-1}/v_m)^{j_m},
 \qquad 0\leq j_m\leq a_m,\quad j_m\in\Z,
\]
has dimension equal to the number of distinct sums
$\sum_{m\in M}m j_m$.
\end{proposition}

\begin{proof}
The required formal quotient can be determined directly. Define
\[
 \Phi:R\longrightarrow k[T,Z_j:j\geq-1]
\]
by
\[
 \begin{aligned}
 X_{-2}&\longmapsto T,& X_j&\longmapsto Z_j &&(j\geq-1),\\
 X_{-2m}&\longmapsto u_mT^m &&&&(m\geq2),\\
 X_{-2m-1}&\longmapsto v_mT^mZ_{2m} &&&&(m\geq1).
 \end{aligned}
\]
This is surjective, and its displayed substitution rules show that
its kernel is exactly $I_{\mathrm{cl}}$: modulo that ideal every
polynomial is its substituted polynomial in $X_{-2}$ and the $X_j$
with $j\geq-1$. Equivalently, mapping $T$ and $Z_j$ to the
corresponding classes of $X_{-2}$ and $X_j$ gives the inverse of
the induced map. Thus, purely formally,
\[
 R/I_{\mathrm{cl}}\simeq k[T,Z_j:j\geq-1].
\]
This isomorphism respects the multigrading with $\deg T=0$ and
$\deg Z_j=e_j$. In particular, its component of multidegree
$\alpha$ is the free rank-one $k[T]$-module
\[
 k[T]\prod_{j\geq-1}Z_j^{\alpha_j}.
\]
Every multi-index and every polynomial here has finite support.

The ideal $I_{\mathrm{cl}}$ is multigraded, and the classical
identities \eqref{eq:negativeidentities} show that it lies in
$\ker\mathrm{ev}$. We also need only classical facts to see that
$S_j\ne0$ for every $j\geq-1$. Indeed,
$S_{-1}=\gamma>0$ and $S_0=\tfrac12\log(2\pi)>0$; for positive
even $j$ this follows from \eqref{eq:Seven}. For positive odd $j$,
\eqref{eq:Sodd} reads
\[
 S_j=\zeta(-j)
 \left(\frac{\zeta'(j+1)}{\zeta(j+1)}-\gamma-\log(2\pi)\right).
\]
Here $\zeta(-j)\ne0$, while the parentheses are strictly negative
because $\zeta'(j+1)<0$ and $\zeta(j+1)>0$.

Suppose now that a multihomogeneous polynomial $f$ of multidegree
$\alpha$ vanishes under numerical evaluation. Its class in the
formal quotient has the unique form
$P(T)\prod_j Z_j^{\alpha_j}$. Hence
\[
 0=P(Y)\prod_{j\geq-1}S_j^{\alpha_j}.
\]
The product is nonzero, and $Y$ is transcendental over $k$;
therefore $P=0$ and $f\in I_{\mathrm{cl}}$. A multigraded ideal
is generated by its multihomogeneous elements. It follows that
every multigraded ideal contained in $\ker\mathrm{ev}$ is contained
in $I_{\mathrm{cl}}$, as asserted.

Finally, the products in the statement equal
\[
 \left(\prod_{m\in M}S_{2m}^{a_m}\right)
 Y^{\sum_{m\in M}m j_m}.
\]
The first factor is nonzero and independent of the choices of
$j_m$. Distinct powers of the transcendental number $Y$ are
linearly independent over $k$, giving the stated dimension.
This also includes $M=\varnothing$, when the only product is $1$
and the only sum is $0$.
\end{proof}

With all $a_m=1$, the dimension for $M=\{1,\ldots,N\}$ is
$1+N(N+1)/2$, since the subset sums fill the interval from zero
to $N(N+1)/2$ by induction. For $M=\{2^i:0\leq i<N\}$ the $2^N$
products are linearly independent by uniqueness of binary expansion.

The multigrading is essential to the unconditional ideal assertion.
It proves that each homogeneous component injects under evaluation;
excluding cancellation between different multidegrees is the stronger
assertion of Theorem~\ref{thm:ideal}.

\section{Sparse zeta derivatives at integer arguments}\label{sec:sparse}

Passing from a series to its logarithm preserves the field of each
initial segment. A selection with gaps requires a different argument.
We give an exact formula that depends only on how many orders have
been selected up to each cutoff on the two sides of the functional
equation.

\subsection{An exact rank formula}

Let $F=M_0$ or $F=\mathcal P$, and set $\xi=L+\gamma_0$. With
$U_k(z)=\zeta(k+z)/(a_kz^{\nu_k})$ as in
Lemma~\ref{lem:normalized-functional-equation}, put
\[
 A_{n,d}=[z^d]U_{-n}(z),\qquad
 B_{n,d}=[z^d]U_{n+1}(-z)\qquad(n,d\geq0).
\]
Both constant terms are one. For $d\geq1$ these coordinates are
ordinary derivatives up to nonzero factors in $M_0$, with two
conventions. At a trivial zero $A_{2m,d}$ uses the derivative of
order $d+1$ for $m\geq1$, and at the pole
$B_{0,d}=-\gamma_{d-1}/(d-1)!$.

For each $n$ choose finite sets $I_n,J_n$ of positive orders, empty
for all but finitely many $n$. Select $A_{n,i}$ for $i\in I_n$ and
$B_{n,j}$ for $j\in J_n$. Let $E$ be the field they generate over
$F$, and write $N$ for the number of selected coordinates. Define
\begin{equation}\label{eq:sparsedef}
 p_n(m)=|I_n\cap[1,m]|+|J_n\cap[1,m]|,\qquad
 \delta_n=\max_{m\geq0}\{p_n(m)-m\},\qquad
 \delta=\sum_n\delta_n .
\end{equation}
Here $p_n(0)=0$ and $[1,m]$ denotes the integer interval
$\{1,\ldots,m\}$.

\begin{theorem}[Sparse derivatives]\label{thm:sparse}
For every finite selection as above,
\begin{equation}\label{eq:sparserank}
 \trdeg_{F(\xi)}E(\xi)=N-\delta,\qquad
 \trdeg_F E=N-\max\{0,\delta-1\}.
\end{equation}
For $\delta=0$, the number $\xi$ is transcendental over $E$.
For $\delta\geq1$ it is algebraic over $E$, and for $\delta\geq2$
it belongs to $E$.
\end{theorem}

\begin{proof}
The coordinates $\xi$ and all $B_{n,d}$ with $d\geq1$ are
algebraically independent over $F$. Indeed, by
Propositions~\ref{prop:relative} and~\ref{prop:periodfield}, we
may start with the relative family \eqref{eq:relativefamily}.
Replace $L$ by $\xi$ and the Stieltjes constants by the $B_{0,d}$.
For $n\geq1$ the remaining coordinates are the $A_{n,d}$ up to
nonzero scalars in $F$. The identity
$U_{-n}(z)=\Phi_n(z)U_{n+1}(-z)$ gives the triangular change
\begin{equation}\label{eq:sparsetoeplitz}
 A_{n,i}=\sum_{j=0}^i\phi_{n,i-j}(\xi)B_{n,j},\qquad
 \sum_{d\geq0}\phi_{n,d}(W)z^d
 =\exp\!\left((W-H_n)z+\sum_{d\geq2}b_{n,d}z^d\right).
\end{equation}
It has diagonal entries one. Each $\phi_{n,d}(W)$ belongs to
$M_0[W]$ and has leading term $W^d/d!$. Put $\phi_{n,d}=0$ for
$d<0$.

\emph{Rank over $F(\xi)$.}
Fix $n$ and suppress it in the notation. The rank of the affine
forms in the independent $B_j$, $j\geq1$, is the rank of their
linear parts. The $B_j$ rows are unit vectors and the $A_i$ rows
have entries $\phi_{i-j}(\xi)$. Any minor of the latter matrix
with increasing row and column indices $r_a,s_a$ satisfying
$r_a\geq s_a$ for each $a$ is nonzero. Indeed, the coefficient
of $W^{\sum_a(r_a-s_a)}$ in the determinant is
\[
 \det\left(\frac{1}{(r_a-s_b)!}\right)_{a,b},
\]
where a negative factorial in the denominator means a zero entry.
Multiplying rows by $r_a!$ and columns by $1/s_b!$ gives the matrix
$\binom{r_a}{s_b}$. The general criterion for Pascal minors is given in \cite{Kersey}.
For a direct proof, the entries count north and east lattice paths
from $(-s_b,s_b)$ to $(0,r_a)$. In the determinant expansion,
intersecting families cancel by exchanging tails at the first
intersection, ordered by $x+y$ with a fixed rule for ties.
An inverted pair must intersect since the order of its $x$ coordinates
reverses by the time the lower endpoint is reached. The identity
matching admits disjoint paths by moving north first and then east.
This proves positivity, and $\xi$ is transcendental over $F$.

Through order $m$ the rows use only the first $m$ columns, so at
least $\delta_n$ rows must be discarded. Discard the first
$\delta_n$ selected $A$ rows in increasing order. There are enough
such rows since at most $m$ of the $B$ rows occur through order
$m$. The number of remaining rows through order $m$ is
\[
 |J\cap[1,m]|+\max\{0,|I\cap[1,m]|-\delta_n\}\leq m.
\]
Indeed, when the maximum vanishes this follows from
$|J\cap[1,m]|\leq m$; otherwise it is precisely
$p_n(m)-\delta_n\leq m$.
Reserve column $j$ for each selected $B_j$, then match the remaining
$A$ rows in increasing order to the smallest unused columns.
Each matched column is at most its row index by the prefix bound.
Expansion along the unit rows leaves a nonzero minor of the type
just proved. The different orbits use disjoint sets of independent
variables, so summing their ranks proves the first formula.

\emph{Recovering the shared parameter.}
Call $r$ a record in orbit $n$ if $p_n(r)-r$ strictly exceeds all
its earlier values, starting at zero. The number of records is
$\delta$. At each record both rows of order $r$ occur and the
earlier rows span all $r-1$ columns by the rank formula for that
prefix. Hence there is an affine relation over $F(W)$ of the form
\begin{equation}\label{eq:sparserecord}
 A_r-B_r+\sum_{i<r}\alpha_i(W)A_i
       +\sum_{j<r}\beta_j(W)B_j+c(W)=0
 \quad\text{at } W=\xi ,
\end{equation}
where the sums use only selected positive orders. It is an identity
of affine forms under \eqref{eq:sparsetoeplitz} with $W$ in place
of $\xi$. With the observed values held fixed, the left side is
a nonzero rational function of $W$. Otherwise clearing denominators
and comparing coefficients would give a nontrivial affine relation
over $F$ in this orbit. Such a relation is impossible since the
highest $A_i$ contributes the unique top power $\xi^i/i!$ in the
independent variables $\xi,B_1,B_2,\ldots$, and the $B_j$ alone
are independent. Thus any record makes $\xi$ algebraic over $E$.
With no record the first formula gives independence of all selected
coordinates together with $\xi$. This proves the second formula.

Suppose now that there are two records, of orders $r$ and $q$,
ordered with $r<q$ if they are in the same orbit. Any record of
order one immediately gives $\xi=A_1-B_1+H_n$. Otherwise let
$w$ be any $E$-conjugate of $\xi$. Such a $w$ is transcendental
over $F$, since the embedding that sends $\xi$ to $w$ fixes $F$.
Thus every nonzero denominator in $F[W]$ occurring in the record
equations is nonzero at $w$, and $w$ satisfies both equations.
In the first, $A_r-B_r$ involves only $\xi$ and $B_j$ with $j<r$
in that orbit. The first record therefore makes $w$ algebraic over
$F(\xi,B_j:j<r)$ in its orbit. This field does not involve
$B_{q-1}$ from the second record: the orbits are different, or
$q-1\geq r$ when the records belong to the same orbit.
Consequently $B_{q-1}$ is still transcendental over the field
generated by $F$,
$\xi$, $w$ and all the other $B$ coordinates. Substitute the
actual $A_i$ from \eqref{eq:sparsetoeplitz} in the second relation
at $W=w$. The coefficient of $B_{q-1}$ must vanish. By the
formal identity at $W=w$ it is
\[
 \phi_{n,1}(\xi)-\phi_{n,1}(w)=\xi-w ,
\]
where $n$ denotes the orbit of the second record. Hence $w=\xi$,
and separability gives $\xi\in E$.
\end{proof}

\subsection{The degree with one record}

For $\delta=1$ the algebraic degree may be arbitrarily large.
There is an exact formula using a single determinant. Suppress the
orbit index at the unique record $r$, put $I=I_n\cap[1,r]$,
$J=J_n\cap[1,r]$ and $D=[1,r]\setminus J$. Then $|I|=|D|+1$.
Form the determinant with rows $i\in I$, columns indexed by $D$
in increasing order, and one last column,
\[
 P(W)=\det\left[
 \bigl(\phi_{i-s}(W)\bigr)_{s\in D}\ \Bigg|\
 A_i-\sum_{j\in J}\phi_{i-j}(W)B_j-\phi_i(W)
 \right]_{i\in I}.
\]
View it as an affine polynomial in the selected coordinates, with
coefficients in $F[W]$, and let $g(W)$ be the monic greatest common
divisor of these coefficients, including the constant term. Then
\begin{equation}\label{eq:sparsedegree}
 [E(\xi):E]=\sum_{i\in I}i-\sum_{s\in D}s-\deg g .
\end{equation}

Indeed, \eqref{eq:sparsetoeplitz} gives $P(\xi)=0$. The columns
$\{0\}\cup D$ in increasing order are admissible for the rows $I$
by the prefix bounds before $r$. The minor argument above shows
that the constant term in the selected coordinates has degree
$\sum I-\sum D$ in $W$. The terms involving $A_i$ or $B_j$ have
strictly smaller degree since $i,j>0$. The columns in $D$ have
full rank, so some coefficient of an $A_i$ is nonzero. The
primitive part $P/g$ is irreducible by Gauss's lemma, being affine
linear and nonconstant in the selected coordinates over $F(W)$.
By Theorem~\ref{thm:sparse}, all selected coordinates are
algebraically independent over $F$ when $\delta=1$. The
other selected coordinates therefore generate a
purely transcendental extension of the prefix field. Since
$g(\xi)\ne0$, the primitive part vanishes at $\xi$ and has
positive degree in $W$. Its irreducibility thus persists in
$E[W]$, proving \eqref{eq:sparsedegree}.
For example, selecting $B_1,\ldots,B_r,A_r$ in one orbit gives
$D=\varnothing$ and $g=1$, hence degree exactly $r$.

\subsection{Even derivatives and first derivatives}

\begin{corollary}[An even derivative basis]\label{cor:evenbasis}
The family
\begin{equation}\label{eq:evenbasis}
 \{\xi\}\cup\{\gamma_{2j-1}:j\geq1\}
 \cup\{\zeta^{(2j)}(k):j\geq1,\ k\in\Z\setminus\{1\}\}
\end{equation}
is algebraically independent over $F$ and generates
$F\mathcal K$ over $F$.
\end{corollary}

\begin{proof}
For $n=0$ or odd $n$ the selected orders on both sides are
$2,4,6,\ldots$. For even $n\geq2$ they are odd on the $A$ side
and even on the $B$ side. Thus no finite selection has a record.
For generation, recover $B_{n,2j-1}$ inductively, given the
earlier orders and $B_{n,2j}$. In the first case
$A_{n,2j}-B_{n,2j}$ has coefficient $\xi-H_n\ne0$ on
$B_{n,2j-1}$. In the second case $A_{n,2j-1}$ has coefficient
one on it. Equation \eqref{eq:sparsetoeplitz} now recovers all
the $A$ coordinates as well, so Proposition~\ref{prop:coordinate-fields}
gives the claimed equality.
\end{proof}

\begin{corollary}[First derivatives over the algebraic numbers]
\label{cor:firstorder}
For a finite set $D\subset\Z\setminus\{1\}$, let $p$ count the
integers $m\geq1$ with $\{1-2m,2m\}\subset D$. Then
\[
 \trdeg_{\Qbar}\Qbar\bigl(\zeta'(k):k\in D\bigr)
 =|D|-\max\{0,p-2\}.
\]
In particular any five distinct first derivatives are algebraically
independent. Six are dependent precisely when they form three
such pairs.
\end{corollary}

\begin{proof}
Put $Y=\zeta(2)$ and $u_m=\zeta(2m)/Y^m\in\Q^*$. For a complete
pair write
\[
 s_m=H_{2m-1}+\frac{\zeta'(1-2m)}{\zeta(1-2m)},\qquad
 z_m=\frac{\zeta'(2m)}{u_m}=Y^m(\xi-s_m),
\]
using Lemma~\ref{lem:normalized-functional-equation}. These are
invertible rational affine changes. The selected $\zeta'(-2m)$
are independent together with $Y$ by Corollary~\ref{cor:leading}.
Over $M_0(\xi)$, the $s_m$ and all remaining unpaired derivatives
apart from these leading derivatives are independent. Indeed each
uses a separate $B_{n,1}$ with a nonzero coefficient, including
$\zeta'(0)=-L/2$ if selected. Hence all coordinates except the
$p$ values $z_m$ are independent together with $Y,\xi$ over
$\Qbar$.

One $z_m$ contributes one further degree. Two of them, with $m>\ell$,
recover both $Y$ and $\xi$ algebraically since
\[
 (s_m-s_\ell)Y^m+z_m-z_\ell Y^{m-\ell}=0,\qquad
 \xi=s_m+z_m/Y^m .
\]
The leading coefficient is nonzero by independence. Every further
$z_m$ belongs to the field obtained by adjoining $Y,\xi$, so the
total contribution is $\min\{p,2\}$.
\end{proof}

\subsection{The complete relation ideal for integer zeta expansions}

For each integer $k$ write $a_{k,r}=[z^{\nu_k+r}]\zeta(k+z)$,
$r\geq0$. Thus $a_{k,0}=a_k\ne0$, even at a pole or a trivial zero.
The field
\[
  \mathcal J=\Qbar(a_{k,r}:k\in\Z,\ r\geq0)
\]
contains all the $S_n$ by \eqref{eq:negativeS} and
\eqref{eq:normalization}. The next result gives polynomial relations
also for the two-sided ordinary coefficients, where the reflection
formulas involve divisions.

Introduce polynomial variables $\mathsf C_{k,r}$, put $\mathsf C_k=\mathsf C_{k,0}$, and
invert all $\mathsf C_k$. In this ring put
\[
 \mathsf J_{k,d}=[z^d]\log\left(1+\sum_{r\geq1}
                  \frac{\mathsf C_{k,r}}{\mathsf C_k}z^r\right).
\]
Write $\mathsf D_{n,d}$ for the affine expressions $D_{n,d}$ of
Section~\ref{sec:jets} with $J$ replaced by $\mathsf J$.

\begin{theorem}[All integer coefficients]\label{thm:jetideal}
In the localized ring the kernel of $\mathsf C_{k,r}\mapsto a_{k,r}$
is generated by the differences of the two sides in the following list.
\begin{align*}
 \mathsf C_1&=1,\quad \mathsf C_0=-1/2,\quad \mathsf C_{1-2m}=\zeta(1-2m)\in\Q
       &&(m\geq1),\\
 \mathsf C_{2m}&=u_m \mathsf C_2^m &&(m\geq2),\\
 \mathsf C_{2m+1}&=-v_m \mathsf C_2^m \mathsf C_{-2m} &&(m\geq1),\\
 \mathsf D_{n,1}&=\mathsf D_{0,1} &&(n\geq1),\\
 \mathsf D_{n,d}&=\mathsf C_d &&(n\geq0,\ d\geq2).
\end{align*}
The ordinary polynomial kernel is the contraction of this ideal.
Moreover
\begin{equation}\label{eq:Jfield}
 \mathcal J=\Qbar(J_{k,d}: k\in\Z,\ d\geq1),\qquad
 \mathcal K=\mathcal J(\pi),\qquad [\mathcal K:\mathcal J]=2 .
\end{equation}
\end{theorem}

\begin{proof}
The first three lines are the leading coefficients in the functional
equation, using $S_{2m}=-\zeta'(-2m)$ in \eqref{eq:negativeidentities}.
The last two are Lemma~\ref{lem:normalized-functional-equation}.
Over the Laurent ring of the $\mathsf C_k$, the change to the $\mathsf J_{k,d}$
is a polynomial automorphism by formal exponentiation. Now keep
$\mathsf C_2$ and the $\mathsf C_{2m+1}$ for $m\geq1$ as invertible variables.
The first three lines eliminate every other leading coefficient
and its inverse. Keep $\mathsf D_{0,1}$ in place of $\mathsf J_{1,1}$.
The last two lines then solve successively for every remaining
positive-label logarithmic variable. The quotient is a polynomial
ring in $\mathsf D_{0,1}$ and all $\mathsf J_{-n,d}$, $n\geq0$,
over the stated Laurent ring. Its coordinates evaluate to the
independent family in the proof of Theorem~\ref{thm:abslogs}, with
$\pi^2$ replaced by $\pi^2/6$. This proves injectivity after the
eliminations. The original kernel is obtained by contraction because
all inverted elements evaluate to nonzero numbers.

The leading coordinates $\mathsf C_d$, $d\geq2$, are recovered on evaluation
from $D_{0,d}$. Conversely the logarithmic coefficients are rational
in the ordinary coefficients. This gives the first equality of
\eqref{eq:Jfield}, and Theorem~\ref{thm:abslogs} gives the rest.
\end{proof}

To test a finite polynomial one may substitute the solved expressions
and clear the finitely many leading denominators. Only logarithmic
orders up to the largest one used are needed. For instance, take the three pairs in
Corollary~\ref{cor:firstorder} indexed by $1,2,3$. The two polynomials
\[
  (s_1-s_2)T^2+z_1T-z_2,\qquad
  (s_1-s_3)T^3+z_1T^2-z_3
\]
share the root $Y$. Their resultant gives an explicit relation
among these six derivatives. It is not identically zero, as one
can specialize the polynomials to $T^2$ and $T^3-1$.

\section{Algebraic logarithms and exponentials}\label{sec:exponentials}

We now determine which elements of $\overline{\mathcal K}$ have
algebraic exponentials. The extra source statement used here is
comparison genericity on finite stages containing Kummer pairs as
well as the odd zeta objects. We use \cite[Definition 9.1, Theorem 9.2
and Propositions 37.2 and 50.3]{XXIX} on those stages. The restriction
(G) of Section~\ref{sec:inputs} concerned only Tate and odd zeta objects.

\subsection{Adjoining logarithms of algebraic numbers}

Put
\[
 \mathcal L=\{\ell\in\C:e^\ell\in\Qbar^\times\},
 \qquad \tau=2\pi i .
\]
This is a $\Q$-vector space. A change of branch does not change
the class of $\ell$ in $\mathcal L/\tau\Q$.

\begin{theorem}[Kummer logarithms over the zeta field]\label{thm:kummer}
If $\ell_1,\ldots,\ell_b\in\mathcal L$ have linearly independent
classes over $\Q$ modulo $\tau\Q$, then they are algebraically
independent over $\mathcal K$. In particular,
\begin{equation}\label{eq:logintersection}
 \overline{\mathcal K}\cap\mathcal L=\tau\Q .
\end{equation}
\end{theorem}

\begin{proof}
First we prove joint independence of $\tau,\ell_1,\ldots,\ell_b$
and any finite list $\zeta(d_1),\ldots,\zeta(d_q)$ with distinct odd
$d_j\geq3$. Write $\alpha_i=e^{\ell_i}$ and choose a number field
containing the $\alpha_i$. Take the arithmetic tensor category
generated by the Tate line, the chosen odd zeta extensions and the
systems induced to $\Q$ from the relative cohomology groups
\[
 H^1(\mathbb G_m,\{1,\alpha_i\}).
\]
The assertion on induced pairs is part of \cite[Proposition 37.2]{XXIX}.
In the chosen complex embedding each such group is an extension of
$\Q(-1)$ by $\Q(0)$. A path from $1$ to $\alpha_i$ of the prescribed
winding and a positive loop around zero give the Betti coordinates.
The boundary class and $dx/x$ give the de Rham coordinates. With these
choices the de Rham to Betti matrix is
\begin{equation}\label{eq:kummermatrix}
 \begin{pmatrix}1&\ell_i\\0&\tau\end{pmatrix}.
\end{equation}
Indeed the two entries of the second column are precisely the path
and loop integrals. The Hodge line $F^1$ is generated by this
column, so the extension class is $\ell_i$ modulo $\tau\Q$.
See also \cite[Section 10.2]{HW} for the logarithm period calculation.

We spell out the passage from one embedding to the arithmetic
comparison. On the Betti side the induced object is a direct sum
over embeddings as a rational mixed Hodge structure. On the de Rham
side extension to $\Qbar$ splits the coefficient field into its
embedding factors. Projection to the chosen Betti summand and
inclusion of the corresponding de Rham factor are therefore given
by matrices over $\Qbar$. Thus the entries in \eqref{eq:kummermatrix}
are values of regular functions over $\Qbar$ on the arithmetic
comparison torsor, using the inverse of $P$. The same holds for
\eqref{eq:zetamatrix}. We need no arithmetic splitting by embeddings.

Let $H$ be the group of the full tensor subcategory of rational mixed
Hodge structures generated by the realizations of this finite stage
and closed under subquotients. The Hodge realization gives a map
from $H$ to the arithmetic Betti group. Restriction maps $H$ onto
the Hodge group $H_s$ of the selected summands, the odd extensions
and the Tate line, by Tannaka duality \cite[Proposition 2.21]{DM}.

We claim that $H_s=\Ga^{b+q}\rtimes\Gm$. The computation of
Lemma~\ref{lem:group} applies in mixed Hodge structures. The only
new issue is the repeated weight $-1$. If the projection of the
additive kernel to this weight were proper, a nonzero rational
linear functional $(c_i)$ would annihilate it. Pull the direct sum
of the Kummer extensions back along the diagonal $\Q(-1)$ and
push the kernel out along $(c_i)$. The resulting extension has
trivial action of the additive kernel, so it splits as a representation
of the torus. Its Hodge class is $\sum_i c_i\ell_i$ modulo $\tau\Q$,
a contradiction. The other weights are distinct and different from
$-1$. Each is present by the nonsplitting argument of
Lemma~\ref{lem:group}. This proves the claim.

Since $H_s$ is connected, $H^\circ$ still surjects onto it. Acting
on the inverse comparison on the Betti side by $H^\circ$ preserves
the geometric component. In the indicated matrix entries its orbit
therefore contains all tuples
\[
 \bigl(t\tau,\ (\ell_i+u_i\tau)_{i=1}^b,\
             (\zeta(d_j)+v_j\tau^{d_j})_{j=1}^q\bigr),
 \qquad t\in\C^\times,\quad u_i,v_j\in\C.
\]
These tuples are Zariski dense in affine space. By
\cite[Proposition 50.3]{XXIX}, a polynomial over $\Qbar$ vanishing
at the actual tuple vanishes on the whole component and hence on
this orbit. It must be zero.

Taking finite lists proves independence of the logarithms over
$M_0$. They belong to $\mathcal P$, over which the family
\eqref{eq:relativefamily} is free by Proposition~\ref{prop:periodfield}.
Combining these two independences gives independence of the logarithms
over $\mathcal K$ by \eqref{eq:Krelativejets}. A single logarithm
outside $\tau\Q$ is therefore transcendental over $\mathcal K$.
The reverse inclusion in \eqref{eq:logintersection} is immediate.
\end{proof}

\begin{corollary}[Exponentials of rational expressions]\label{cor:strongexp}
For every $u\in\mathcal J$ one has
\[
                    e^u\in\Qbar\quad\Longleftrightarrow\quad u=0 .
\]
Equivalently, the exponential induces an injective homomorphism
from $(\mathcal J,+)$ to $\C^\times/\Qbar^\times$.
\end{corollary}

\begin{proof}
By \eqref{eq:logintersection} any such exponent must belong to
$2\pi i\Q$. A nonzero member of this line would recover $\pi$
over $\mathcal J$, contradicting the quadratic degree in
\eqref{eq:Jfield}.
\end{proof}

In particular this criterion applies to every defined rational
expression over $\Qbar$ in the $S_n$, the Stieltjes constants and
all derivatives at regular integer arguments. For a finite list
of such exponents, the multiplicative rank of their exponentials
modulo algebraic numbers equals the dimension of their rational
linear span. Indeed, after clearing denominators the two relation
lattices agree.

\begin{corollary}[Algebraic powers]\label{cor:powers}
Fix logarithms $\ell_i$ as in Theorem~\ref{thm:kummer}. For
$x_0,\ldots,x_b\in\overline{\mathcal K}$,
\begin{equation}\label{eq:powers}
 \exp\left(x_0+\sum_{i=1}^b x_i\ell_i\right)\in\Qbar
 \quad\Longleftrightarrow\quad
 x_0\in\tau\Q\quad\text{and}\quad x_i\in\Q\ (1\leq i\leq b).
\end{equation}
In particular, for $\alpha\in\Qbar^\times\setminus\{1\}$ and
$x\in\overline{\mathcal K}$, any chosen value of $\alpha^x$ is
algebraic exactly when $x\in\Q$.
\end{corollary}

\begin{proof}
If the exponent on the left is in $\mathcal L$, its class must
be a rational linear combination of the classes of the $\ell_i$.
Otherwise Theorem~\ref{thm:kummer} applied to the enlarged list
contradicts the displayed linear expression, since independence
persists over $\overline{\mathcal K}$. Subtract that rational
combination and use independence again to compare coefficients.
The converse follows by taking rational powers. For a root of
unity $\alpha\ne1$, any logarithm is a nonzero rational multiple
of $\tau$, so \eqref{eq:logintersection} applies directly.
\end{proof}

\subsection{Linear forms in all integer derivatives}

The following result includes both sides of each functional equation
and does not require the comparison argument with Kummer pairs.

\begin{theorem}[Simultaneous linear independence]\label{thm:alllinear}
The following indexed family is linearly independent over $\Qbar$.
\begin{equation}\label{eq:alllinear}
 \begin{split}
 &1,\ \pi,\quad \gamma_j\ (j\geq0),\quad \zeta(k)\ (k\geq2),\\
 &\zeta^{(r)}(k)\quad(k\in\Z\setminus\{1\},\ r\geq1).
 \end{split}
\end{equation}
Equivalently one may replace the entries other than $1,\pi$ by
\begin{equation}\label{eq:alllinearSR}
 S_n\ (n\in\Z),\qquad \gamma_j\ (j\geq1),\qquad
 \zeta^{(r)}(k)\ (k\ne1,\ r\geq2),\qquad \zeta'(k)\ (k\geq2),
\end{equation}
where $k$ is integral throughout.
\end{theorem}

\begin{proof}
Take a finite relation and fix an orbit $\{-n,n+1\}$ with $n\geq1$.
Let $d\geq1$ be the largest normalized order occurring in it.
By \eqref{eq:sparsetoeplitz} the coefficient of the free variable
$B_{n,d}$ comes only from the top two possible terms, with factors
\[
 (d+\nu_{-n})!\,a_{-n},\qquad (-1)^d d!\,a_{n+1}.
\]
The ratio $a_{-n}/a_{n+1}$ is a nonzero rational multiple of
$\pi^{-2\lceil n/2\rceil}$, by Euler's even evaluation for odd $n$
and \eqref{eq:evenderivative} for even $n$. The two factors are
therefore linearly independent over $\Qbar$. Independence of the
$B$ coordinates over $M_0(\xi)$ forces both algebraic multipliers
to vanish. Descending in $d$ leaves only the leading terms in
these orbits.

At zero, $\zeta^{(r)}(0)$ is a polynomial in $L$ over
$M_0(\gamma_j:j\geq0)$ with leading term $-L^r/2$, by
\eqref{eq:normalized-chi} and $U_0(z)=\Phi_0(z)U_1(-z)$.
Comparing highest powers removes these terms successively.
Independence of the $\gamma_j$ over $M_0$ removes their coefficients.
The remaining entries are nonzero rational multiples of distinct
monomials
\[
 1,\quad \pi,\quad \pi^{2m},\quad
 \zeta'(-2m),\quad \pi^{2m}\zeta'(-2m)\qquad(m\geq1).
\]
Corollary~\ref{cor:leading} finishes the proof. Equations
\eqref{eq:negativeS} and \eqref{eq:normalization} give the equivalent
list by invertible affine changes in the presence of $1$.
\end{proof}

\begin{corollary}[Multiplicative independence]\label{cor:allpowers}
Let $\mathcal A$ denote the indexed family \eqref{eq:alllinearSR}.
For every nonzero algebraic linear combination $u$ of its members,
$e^u$ is transcendental. The family
\[
 \{e^a:a\in\mathcal A\}\ \cup\
 \{p^a:p\text{ prime},\ a\in\mathcal A\}
\]
is multiplicatively independent modulo $\Qbar^\times$, with real
prime logarithms in the powers.
\end{corollary}

\begin{proof}
All entries lie in $\mathcal J$. Theorem~\ref{thm:alllinear}
excludes both $u\in\tau\Q$ and $u\in\Q$. The first assertion follows
from Corollary~\ref{cor:strongexp}. For the product statement group
the exponents according to their bases in \eqref{eq:powers}.
The prime logarithms have independent classes by unique factorization.
Thus each grouped exponent must have all its coefficients zero.
\end{proof}

For example, the numbers $e^\gamma$, $\sqrt{2\pi}$,
$A=e^{S_1}$ and $e^{\zeta(3)/(4\pi^2)}$ occur together. The
conclusion about products concerns multiplicative independence.
It does not assert algebraic independence of these exponentials.

\section{Rational arguments}\label{sec:rational}

\subsection{A rank formula in Bernoulli polynomials}

For $n\geq0$ and $x>0$ we use the normalization of Hajli and
P\'erez-Marco \cite[Theorem 1.4]{HP},
\begin{equation}\label{eq:shiftdef}
 S_n(x)=-\zeta'(-n,x)-H_n\zeta(-n,x),
 \qquad \zeta(-n,x)=-\frac{B_{n+1}(x)}{n+1}.
\end{equation}
Here $\zeta(s,x)$ denotes Hurwitz zeta and the prime denotes the
$s$-derivative. Indeed their modified coefficient is
$B_{n+1}(1-x)/(n+1)!$. In particular $S_n(1)=S_n$.
For rational $x>0$,
\begin{equation}\label{eq:shiftstep}
 S_n(x+1)-S_n(x)=x^n(H_n-\log x)\in\mathcal P .
\end{equation}
This follows from $\zeta(s,x+1)=\zeta(s,x)-x^{-s}$.
For the classical Hurwitz and Dirichlet formulas below see
\cite[Sections 25.11 and 25.15]{DLMF}.

Take a common denominator $q\geq3$ and put $G_q=(\Z/q\Z)^\times$.
For a rational $y$, let $\langle y\rangle$ denote its representative
in $(0,1]$ modulo $\Z$. For each pair $(n,x)$ with $qx\in\Z$
define the rational vector
\[
 b_n(x)=\bigl(\zeta(-n,\langle tx\rangle)\bigr)_{t\in G_q}
       =-\frac{1}{n+1}
           \bigl(B_{n+1}(\langle tx\rangle)\bigr)_{t\in G_q}.
\]
It is well defined on the residue classes $t$. Use a separate copy
of $\Q^{G_q}$ for each $n$.

\begin{theorem}[Ranks at rational shifts]\label{thm:shiftrank}
For any finite family of linear forms
$U_i=\sum_{n,x} c_{i,n,x} S_n(x)$ with $c_{i,n,x}\in\mathcal P$
and positive rational shifts of common denominator $q$,
\begin{equation}\label{eq:bernoullirank}
 \trdeg_{\mathcal P}\mathcal P(U_i:i)
  =\operatorname{rank}_{\mathcal P}
     \left(\left(\sum_x c_{i,n,x}\,b_n(x)\right)_n\right)_i .
\end{equation}
Every polynomial relation over $\mathcal P$ among the $U_i$ is
generated by affine relations. For the individual $S_n(x)$ the
rank is computed by rational arithmetic alone.
\end{theorem}

\begin{proof}
We use the full row theorem of \cite[Theorem 131.1]{XXIX} on
Dirichlet characters. The regular representation on the degree-zero
cohomology of a cyclotomic field supplies all these Artin characters
over $\Qbar$ by \cite[Proposition 37.2]{XXIX}. We label the character
object so that its finite Euler product is $L(s,\chi^*)$ for the
primitive inducing character $\chi^*$. This chooses the inverse
character if required by the Frobenius convention.

For every character $\chi$ of $G_q$ and $n\geq0$, denote by
$J_{\chi,n}$ the first normalized logarithmic coefficient of
$L(-n+z,\chi^*)$. In particular the trivial character gives $J_{-n,1}$.
These numbers are jointly independent over $\mathcal P$. Indeed,
the labels have shifts $-n$, their reflected labels have shifts
$1+n$, and distinct characters of $G_q$ have distinct primitive
inducers. Each selected row therefore has a coordinate unique to
it. This argument also proves independence of all the higher
normalized coefficients at these labels together with the first ones.

We need one fact about leading coefficients. If
$L(-n,\chi^*)=0$, then $L'(-n,\chi^*)\in\mathcal P$.
For $n\geq1$ the primitive functional equation
\cite[(25.15.5)]{DLMF} gives a simple zero in the vanishing parity.
Differentiation expresses its derivative as an algebraic multiple
of a power of $\pi$ times $L(n+1,\overline{\chi^*})$.
For $n=0$, nonvanishing at $1$ \cite[Theorem 19.16]{Sutherland}
shows that a zero occurs only for a nonprincipal even primitive
character, and the same argument uses $L(1,\overline{\chi^*})$.
For a character $\psi$ of conductor $f$ the requisite values are
ordinary periods by
\[
 L(k,\psi)=\frac{1}{(k-1)!}\int_0^1
 \frac{\sum_{a=1}^f\psi(a)t^{a-1}}{1-t^f}(-\log t)^{k-1}\,dt .
\]
Here $k\geq2$, or $k=1$ and $\psi$ is nonprincipal. The formula
follows by grouping residue classes. The logarithm power divided by
the factorial is the iterated integral of $du/u$ on
$t<u_1<\cdots<u_{k-1}<1$. This gives an absolutely convergent
period integral, including the cancellation at $1$ when $k=1$.

By \eqref{eq:shiftstep} we may take $x=a/f$ in lowest terms with
$1\leq a\leq f$ and $f\mid q$, including $a=f=1$. Regard
characters modulo $f$ as characters of $G_q$ by inflation. Write
$L_f(s,\chi)$ for the Dirichlet series modulo $f$ with the
corresponding Euler factors omitted. Then
\begin{equation}\label{eq:hurwitzreduce}
 L_f'(-n,\chi)-L_f(-n,\chi)J_{\chi,n}\in\mathcal P .
\end{equation}
In fact $L_f$ is the product of the primitive function with a finite
Euler polynomial whose value at $-n$ is algebraic and whose derivative
there is in $\mathcal P$. The primitive value is algebraic by
\eqref{eq:shiftdef} and character summation. The product rule and
the preceding leading-coefficient calculation prove
\eqref{eq:hurwitzreduce}, even when an omitted Euler factor vanishes.

Fourier inversion gives
\[
 \zeta(s,a/f)=\frac{f^s}{\varphi(f)}
        \sum_{\chi\bmod f}\overline{\chi(a)}L_f(s,\chi).
\]
Consequently $S_n(x)$ differs by an element of $\mathcal P$ from
\[
 -\sum_{\chi\bmod q} d_{\chi,n}(x)J_{\chi,n},\qquad
 d_{\chi,n}(x)=
 \begin{cases}
 f^{-n}\overline{\chi(a)}L_f(-n,\chi)/\varphi(f),
       &\chi\text{ factors modulo }f,\\
 0,&\text{otherwise}.
 \end{cases}
\]
On the other hand, applying the same inversion to $\langle tx\rangle$
at $s=-n$ gives
$b_n(x)_t=\sum_{\chi\bmod q}\overline{\chi(t)}d_{\chi,n}(x)$.
The invertible character matrix therefore identifies the two row
ranks. This proves \eqref{eq:bernoullirank}. Choosing a row basis
expresses the remaining forms affinely in algebraically independent
ones. Substitution of those expressions proves the ideal assertion.
\end{proof}

\begin{corollary}[Reduced residue classes]\label{cor:residues}
For $q\geq3$ and $n\geq1$, the $S_n(a/q)$ with one reduced
representative of each pair $\{a,q-a\}$ are algebraically independent
over $\mathcal P$, jointly for all $n$. The only relations for all
reduced classes over $\mathcal P$ are generated by
\[
 S_n(a/q)-(-1)^{n+1}S_n(1-a/q)\in\mathcal P,
\]
where each expression is equated to its value in the base field.
\end{corollary}

\begin{proof}
For $n\geq1$, the factors omitted at $-n$ are nonzero.
The primitive functional equation and the nonvanishing Euler product
at $1+n$ show that precisely the characters with
$\chi(-1)=(-1)^{n+1}$ have nonzero $L_q(-n,\chi)$. There are
$\varphi(q)/2$ of these. Their columns have full rank in the character
table. Paired rows differ by the indicated sign, so retaining one
from each pair preserves that rank. Different $n$ occupy disjoint
blocks in \eqref{eq:bernoullirank}.
\end{proof}

For example, the four numbers $S_1(1/5),S_1(2/5),S_2(1/5),S_2(2/5)$
are independent over $\mathcal P$. Their exponentials are
multiplicatively independent modulo algebraic numbers, since any
integral relation among the exponents with algebraic exponential
would have value in $\mathcal L\subset\mathcal P$.

\begin{theorem}[Transcendence at every positive rational argument]
\label{thm:rationalshifts}
For $n\geq0$ and $x\in\Q_{>0}$ the number $S_n(x)$ is transcendental.
Moreover,
\begin{equation}\label{eq:shiftexception}
 e^{S_n(x)}\in\Qbar
 \quad\Longleftrightarrow\quad
 n=0\ \text{and}\ x\in\tfrac12+\Z_{\geq0}.
\end{equation}
\end{theorem}

\begin{proof}
If $b_n(x)\ne0$, Theorem~\ref{thm:shiftrank} makes $S_n(x)$
transcendental over $\mathcal P$. Since $\mathcal L\subset\mathcal P$,
its exponential is transcendental as well. This covers all reduced
denominators at least three for $n\geq1$ by
Corollary~\ref{cor:residues}. For $n=0$ the entry at $t=1$ is
$1/2-\langle x\rangle$, nonzero except at half-integers.

For $n\geq1$ and denominator one or two, use
$\zeta(s,1/2)=(2^s-1)\zeta(s)$ and \eqref{eq:shiftstep}. They give
\[
  S_n(x)=c S_n+a+\log\beta,\qquad
  c\in\{1,2^{-n}-1\},\quad a\in\Q,\quad
  \beta\in\Qbar\cap\mathbb R_{>0}.
\]
Indeed the derivative of the factor $2^s-1$ contributes a rational
multiple of $\log 2$, and each shift contributes a rational number
and a rational multiple of a logarithm. The real number $cS_n+a$
is transcendental and belongs to $\mathcal K$. Its exponential is
transcendental by \eqref{eq:logintersection}. Multiplying by $\beta$
preserves transcendence. If $S_n(x)$ were algebraic, $\log\beta$
would belong to $\mathcal K\cap\mathcal L$ and hence vanish by reality,
a contradiction.

Finally $S_0(1/2)=\tfrac12\log 2$ and
\[
  e^{S_0(1/2+j)}
    =\frac{\sqrt 2}{\prod_{r=0}^{j-1}(r+1/2)}
     \qquad(j\geq0).
\]
This is a positive algebraic number different from one. Its real
logarithm is transcendental by the Hermite--Lindemann theorem \cite[Corollary 10.2]{HW}.
\end{proof}

For example, $\exp(S_0(1/3))=\sqrt{2\pi}/\Gamma(1/3)$ is
transcendental, whereas $\exp(S_0(1/2))=\sqrt 2$.
The identity at $1/3$ uses Lerch's formula
\cite[(25.11.18)]{DLMF}.

\subsection{Transcendence degrees of rational Stieltjes blocks}
\label{subsec:rational-stieltjes}

Write $\gamma_j(x)$ for the constants defined by
\[
 \zeta(1+z,x)=z^{-1}
   +\sum_{j\geq0}\frac{(-1)^j}{j!}\gamma_j(x)z^j
 \qquad(x>0).
\]
For related constants defined by restricting harmonic sums to
progressions, see Murty and Pathak \cite{MurtyPathak}. We use the
Hurwitz convention above. Extend the notation $G_q$ to $q=2$,
using representatives
$1\leq a<q$, and let $\chi_0$ denote the principal character.
Set
\[
 C_{\chi,j}=\sum_{a\in G_q}\chi(a)\gamma_j(a/q),\qquad
 e(q)=\#\{\chi\ne\chi_0:\chi(-1)=1\}.
\]
Thus $e(q)=\varphi(q)/2-1$ for $q\geq3$ and $e(2)=0$.
Write $\omega(q)$ for the number of distinct primes dividing $q$.
Here the base field $\mathcal K$ already contains all the ordinary
Stieltjes constants and all the zeta derivatives of Theorem~\ref{thm:main}.

\begin{theorem}[Rational Stieltjes blocks]\label{thm:rational-stieltjes}
For $q\geq2$ and $N\geq0$, set $h=\min\{N+1,\omega(q)\}$. Then
\begin{equation}\label{eq:rational-stieltjes}
 \trdeg_{\mathcal K}\mathcal K\bigl(\gamma_j(a/q):
            a\in G_q,\ 0\leq j\leq N\bigr)
  =N(\varphi(q)-1)+e(q)+h.
\end{equation}
The union of the following three families is a transcendence basis.
\[
 \begin{aligned}
 &C_{\chi,j} &&(\chi\ne\chi_0,\ 1\leq j\leq N),\\
 &C_{\chi,0} &&(\chi\ne\chi_0,\ \chi(-1)=1),\\
 &C_{\chi_0,j} &&(0\leq j<h).
 \end{aligned}
\]
In particular, for $q\geq3$ the numbers $\gamma_0(a/q)$ with one
representative of each pair $\{a,q-a\}$ are algebraically independent
over $\mathcal K$.
\end{theorem}

\begin{proof}
Fourier inversion over $\Qbar$ replaces the block by the $C_{\chi,j}$.
For the Dirichlet function with the Euler factors at $p\mid q$ omitted,
\begin{equation}\label{eq:rational-stieltjes-fourier}
 \sum_{a\in G_q}\chi(a)\zeta(s,a/q)=q^s L_q(s,\chi).
\end{equation}
We separate the positive orders for nonprincipal characters from
the logarithms of algebraic numbers that occur in the other two families.

\emph{Nonprincipal characters in positive orders.}
Distinct characters modulo $q$ have distinct primitive inducing
characters. A primitive character occurs on the degree-zero cohomology
of a cyclotomic field after scalar extension, by the character
decomposition of the regular representation
\cite[Proposition 37.2]{XXIX}. Choose the character or its inverse
according to the Frobenius convention so its Euler product is $L(s,\chi^*)$,
where $\chi^*$ induces $\chi$. At $s=1$ the corresponding twisted
labels are distinct, and their reflected labels are at $s=0$.
For $\chi\ne\chi_0$ all these pairs are disjoint from the Tate labels.
Hence the normalized logarithmic coefficients at $1$ are independent
over $\mathcal P\mathcal K$ by \cite[Theorem 131.1]{XXIX}.
Indeed, append their rows to any finite selection from
\eqref{eq:logfamily}. Each new row has a coordinate unique to that
row in its degree, even in degree one. The old rows generate
$\mathcal P\mathcal K$ over $\mathcal P$ as the selection increases.
Omitting Euler factors translates these coefficients by elements of
$\mathcal P$ \cite[Lemma 131.3]{XXIX}.

For $\chi\ne\chi_0$, Dirichlet's nonvanishing theorem \cite[Theorem 19.16]{Sutherland} gives
$L_q(1,\chi)\ne0$, and
\[
 L_q(1,\chi)=\int_0^1
      \frac{\sum_{a\in G_q}\chi(a)t^{a-1}}{1-t^q}\,dt\in\mathcal P.
\]
The numerator vanishes at $1$, and the integral follows by grouping
the series into complete residue blocks.
Exponentiation of the normalized logarithm, followed by multiplication
by $q^{1+z}L_q(1,\chi)$, is triangular over $\mathcal P$ with nonzero
diagonal. Equation~\eqref{eq:rational-stieltjes-fourier} proves
independence of the first family over $\mathcal P\mathcal K$.

\emph{The constant terms.}
Put $\rho=e^{2\pi i/q}$ and use additive notation $[u]$ for the image
of $u$ in
$V_q=\Q(\rho)^\times\otimes_{\Z}\Q$.
Consider the vectors in $\Qbar\otimes_{\Q}V_q$
\[
 v_a=[q]-\sum_{b=1}^{q-1}\rho^{-ab}[1-\rho^b],
 \qquad w_\chi=\sum_{a\in G_q}\chi(a)v_a .
\]
Replacing each bracket by a complex logarithm, modulo $\Qbar\tau$,
gives $\gamma_0(a/q)-\gamma_0$ from $v_a$. Indeed the additive
character filter gives
\[
 q^{1-s}\zeta(s,a/q)=\zeta(s)+
  \sum_{b=1}^{q-1}\rho^{-ab}\sum_{m\geq1}\frac{\rho^{bm}}{m^s}.
\]
Take constant terms at $s=1$, where the inner sums converge to
$-\log(1-\rho^b)$ with the branches obtained by radial limits.

The Galois action $\rho\mapsto\rho^t$ on $V_q$, acting trivially on
the scalar factor, takes $v_a$ to $v_{at^{-1}}$. Thus $w_\chi$ has
character $\chi$. Since $1-\rho^{-b}$ differs from $1-\rho^b$ by
a root of unity, $v_{-a}=v_a$, so odd characters give $w_\chi=0$
and $C_{\chi,0}\in\Qbar\tau\subset\mathcal K$.
For every nonprincipal even $\chi$, the $\Qbar$-linear extension of
$[u]\mapsto\log|u|$ takes $w_\chi$ to $qL_q(1,\chi)\ne0$.
Indeed, averaging the formulas at $a$ and $-a$ cancels the arguments
of the conjugate logarithms, and
\eqref{eq:rational-stieltjes-fourier} gives the value.
These nonzero vectors have distinct nontrivial characters, whereas the
classes $[p]$ for $p\mid q$ are fixed and independent by prime
factorization. The two sets together are linearly independent.
Choose a rational basis of the span of the finitely many bracketed
classes and lift its members to logarithms of algebraic numbers.
Their classes modulo $\tau\Q$ are linearly independent over $\Q$.
Indeed, after clearing denominators and exponentiating, a relation
between these logarithms would give a product of the corresponding
algebraic numbers equal to a root of unity. This is a relation
between the chosen classes in $V_q$, where torsion vanishes.
By Theorem~\ref{thm:kummer} these logarithms are algebraically
independent over $\mathcal K$. Independent linear forms in them
remain algebraically independent, as do translates by elements of
$\mathcal K$. Thus the second family and all $\log p$ for $p\mid q$
are jointly independent over $\mathcal K$.

\emph{The principal character.}
The first $N+1$ positive coefficients of the logarithm of
\[
 \frac{z\sum_{a\in G_q}\zeta(1+z,a/q)}
      {\varphi(q)\,z\zeta(1+z)}
   =q^z\prod_{p\mid q}\frac{1-p^{-1-z}}{1-p^{-1}}
\]
are obtained from $C_{\chi_0,0},\ldots,C_{\chi_0,N}$ by an invertible
triangular change over $\mathcal K$. With $X_p=\log p$ they are
\begin{equation}\label{eq:principal-moments}
 F_d=\sum_{p\mid q}c_{p,d}X_p^d,\qquad
 c_{p,d}=
 \begin{cases}
  v_p(q)+1/(p-1), &d=1,\\
  \displaystyle\frac{(-1)^{d+1}}{d!}
       \sum_{m\geq1}m^{d-1}p^{-m}, &d\geq2 .
 \end{cases}
\end{equation}
Every coefficient is nonzero and rational, by applying
$(x\,d/dx)^{d-1}$ to $x/(1-x)$ at $x=1/p$ for the second line.
The Jacobian minor of $F_1,\ldots,F_h$ in any $h$ distinct variables
has entries $d c_{p,d}X_p^{d-1}$. Its determinant is nonzero because
different permutations give distinct monomials. The characteristic-zero
Jacobian criterion proves independence of these $h$ forms, also over
the field obtained by adjoining the second family to $\mathcal K$.
All $N+1$ forms together have degree of transcendence at most $h$
by the two bounds from their number and the number of variables.
This proves the formula and the basis assertion, since the last two
families lie in $\mathcal P\mathcal K$.

Finally the odd character sums at order zero belong to $\mathcal K$,
so the differences $\gamma_0(a/q)-\gamma_0(1-a/q)$ do also, by
Fourier inversion. One representative per pair therefore generates
the field at order zero, whose degree of transcendence is
$\varphi(q)/2$ for $q\geq3$.
\end{proof}

For example, the moduli $3$ and $6$ both have two reduced residues.
For $N=1$ the respective degrees over $\mathcal K$ are two and three.
At modulus $6$ a basis is
\[
  \gamma_0(1/6),\qquad \gamma_1(1/6),\qquad \gamma_1(5/6).
\]
Indeed the other constant term differs from the first by an element
of $\mathcal K$, so the three numbers generate the block. The extra
degree comes from the two independent prime logarithms in
\eqref{eq:principal-moments}.

\begin{corollary}[Exceptional rational arguments]
\label{cor:rational-exceptions}
For $x\in\Q_{>0}$, the number $\gamma_0(x)$ is algebraic over
$\mathcal K$ precisely when $x$ is an integer. For $j\geq1$,
$\gamma_j(x)$ is algebraic over $\mathcal K$ precisely when
$x\in\{1,2\}$.
\end{corollary}

\begin{proof}
Use the shift identity
$\gamma_j(x+1)=\gamma_j(x)-(\log x)^j/x$, taking the numerator
as $1$ for $j=0$. For reduced denominator $q\geq3$ the order-zero
claim follows from Theorem~\ref{thm:rational-stieltjes}. At positive
orders the inverse Fourier formula contains a nonzero coefficient
of a nonprincipal $C_{\chi,j}$. Those terms are independent over
$\mathcal P\mathcal K$, which contains the principal term and every
shift correction. For denominator $2$ the identity
$\zeta(s,1/2)=(2^s-1)\zeta(s)$ gives a polynomial in $\log 2$
over $\mathcal K$ of degree $j+1$ with leading coefficient
$2(-1)^j/(j+1)$. Shift corrections have degree at most $j$ in
prime logarithms, which are independent over $\mathcal K$ by
Theorem~\ref{thm:kummer}. At an integer $m\geq1$ the shift correction
is rational in order zero. For $j\geq1$ it is zero when $m=1,2$,
and for $m\geq3$ the sum $\sum_{k=1}^{m-1}(\log k)^j/k$ is a
nonzero homogeneous polynomial of degree $j$ in prime logarithms,
as its coefficients are nonnegative and $k=2$ occurs.
\end{proof}

\subsection{Combining rational shifts and Laurent coefficients}

The two rank problems just considered have different base fields.
When the two families are put together, the functional equation
identifies some of their coordinates. The next theorem describes the
overlap over $\mathcal P$. Fix $q\geq3$, choose one representative
of each pair $\{a,q-a\}$ in $G_q$ to form $\mathcal R_q$, and put
$X_q=\{a/q:1\leq a\leq q\}$.

\begin{theorem}[A joint basis at a fixed denominator]\label{thm:jointq}
Let $N\geq1$ and let $n$ run through a finite set $D$ of positive
integers, with $R_n\geq1$ for each $n$. Over $\mathcal P$ take the
field generated, for all $x\in X_q$, by
\[
 S_0(x),\quad \gamma_j(x)\ (0\leq j\leq N),\quad
 S_n(x),\quad \zeta^{(r)}(-n,x)\ (n\in D,\ 2\leq r\leq R_n),
\]
where $S_n(x)$ is included for every $n\in D$.
The following numbers freely generate this field.
\begin{align*}
 &S_0,\ \gamma_0,\quad
       \gamma_j(a/q) &&(a\in G_q,\ 1\leq j\leq N),\\
 &S_n(a/q) &&(n\in D,\ a\in\mathcal R_q),\\
 &\zeta^{(r)}(-n,a/q) &&(n\in D,\ a\in G_q,\ 2\leq r\leq R_n).
\end{align*}
Its transcendence degree over $\mathcal P$ is
\[
 2+N\varphi(q)+\sum_{n\in D}\left(R_n-\tfrac12\right)\varphi(q).
\]
\end{theorem}

\begin{proof}
Start with $\xi$, the normalized logarithmic coefficients at $1$
of the trivial character through degree $N+1$, those at $1$ of each
nonprincipal primitive inducer through degree $N$, and the following
coefficients at each $-n$, $n\in D$. Take degrees $1,\ldots,R_n$
for the nonvanishing parity and $1,\ldots,R_n-1$ for the vanishing
parity. These are independent over $\mathcal P$ by
\cite[Corollary 131.2]{XXIX}. Indeed the distinct chosen labels contain
no reflected pair, and $\xi$ is the common additional coordinate.

At $1$ the principal Laurent series has a pole. Its first normalized
coefficient for the primitive function is $\gamma_0$, and together
with $\xi$ it gives $S_0=(\xi-\gamma_0)/2$. The remaining principal
coefficients recover the principal sums of orders $1$ to $N$ by
the pole expansion, with nonzero diagonal since the residue is
$\varphi(q)$. The nonprincipal coefficients recover the corresponding
character sums of those orders since $L_q(1,\chi)\ne0$.
Fourier inversion now gives the first line of the proposed basis.
All the prime logarithms lie in the base field here.

At $-n$ the leading coefficients in the two parities are respectively
$L_q(-n,\chi)$ and $L_q'(-n,\chi)$. Both are nonzero elements of
$\mathcal P$ in their respective cases by the calculation in
Theorem~\ref{thm:shiftrank}. Normalized degree $d$ thus gives derivative
order $d$ or $d+1$, respectively, by triangular changes. For order
one the reduced half of the rows suffices by
Corollary~\ref{cor:residues}. At every higher order the full character
matrix is invertible. This proves independence and generation for
the displayed representatives.

All smaller denominators dividing $q$ use a subset of the same
primitive characters. Their Euler factors change the coefficients
by operations over $\mathcal P$, with nonzero constant factors at
$1$ and at $-n$ for $n\geq1$. Finally $S_0(x)$ uses the first
normalized coefficients at zero by \eqref{eq:hurwitzreduce}.
For a primitive label at zero and its reflected dual at one,
the two first coefficients sum to $\xi$ plus an element of
$\mathcal P$ by \cite[Lemma 131.3]{XXIX}. Since $N\geq1$, the
required coefficients at one have all been included. This explains
why the order-zero shifted constants add no further generators.
\end{proof}

\section{Upsilon constants and the scope of the conclusion}
\label{sec:scope}

Mu\~noz and P\'erez-Marco define coefficients $b_k$ and constants
$\Upsilon_n$ by
\begin{align*}
 \frac1{1-e^{-t}}&=\sum_{k=-1}^{\infty}b_kt^k,\\
 \Upsilon_n&=\int_0^{\infty}t^{-n-1}
   \left(\frac1{1-e^{-t}}-\sum_{k=-1}^{n}b_kt^k\right)e^{-t}\,dt,
   \qquad n\geq-1.
\end{align*}
Their integral formulas give $\Upsilon_{-1}=\gamma$ and, for $n\geq0$,
\begin{equation}\label{eq:upsilon}
 S_n=(-1)^{n+1}n!(\Upsilon_n-r_n),\qquad
 r_n=\sum_{k=1}^{n+1}\frac{(-1)^{k+1}}{k!}b_{n-k}H_k\in\Q
\end{equation}
\cite[Theorem 2 and Definition 5]{MP}. The index $-1$ is handled
separately, so no factorial at a negative integer is used.

\begin{corollary}\label{cor:upsilon}
The family
\[
 \{\pi\}\cup\{\Upsilon_n:n\geq-1\}
       \cup\{\gamma_j:j\geq1\}
\]
is algebraically independent over $\Qbar$. In particular,
the Mu\~noz-P\'erez-Marco conjecture \cite[Conjecture 1]{MP} and
the transcendence conjecture for the Upsilon constants
\cite[Conjecture 6]{MP} follow. The algebraic independence question
immediately following that conjecture also has an affirmative answer.
\end{corollary}

\begin{proof}
Apply the rational affine changes \eqref{eq:upsilon} to
Corollary~\ref{cor:core}. The value $\Upsilon_{-1}=\gamma_0$
is counted once. The Mu\~noz-P\'erez-Marco conjecture for the remaining negative indices
is Corollary~\ref{cor:alltranscendence}.
\end{proof}

The integral terminology in \cite{MP} is its notion of exponential
period over $\Q(t,e^{-t})$. The proof above uses the zeta
normalization and the two numerical inputs. It does not require an
identification of that integral class with any other period category.

Each $\Upsilon_n$ is a rational affine expression in a separate
$S_n$ with nonzero slope. In particular, Theorem~\ref{thm:alllinear}
and \eqref{eq:logintersection} show that the exponential of any
nonzero algebraic linear combination of the $\Upsilon_n$ is
transcendental. More generally, for a polynomial $P$ over $\Qbar$
in finitely many $S_n$, reduce $P$ using \eqref{eq:evenideal}
and \eqref{eq:oddideal}. Then
\[
  \exp(P(S))\in\Qbar\quad\Longleftrightarrow\quad
  \text{the reduced polynomial is zero}.
\]
Indeed $P(S)$ belongs to $\mathcal J$. Apply
Corollary~\ref{cor:strongexp} and then Theorem~\ref{thm:ideal}.
The same test applies to a rational expression with nonvanishing
denominator by reducing its numerator.

\end{document}